\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Finite-Tag Discrimination of Positive Spectra: Thermal Euclidean Low-Frequency Fractions and Causal Atom Counts},pdfauthor={Lin Tao}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\dd}{\mathrm{d}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Pp}{\mathcal{P}}

\newcommand{\arcosh}{\operatorname{arcosh}}
\newcommand{\arsinh}{\operatorname{arsinh}}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Dirac}{\mathsf{d}}
\newcommand{\T}{\mathsf{T}}
\newcommand{\Wad}{W^{\mathrm{ad}}}
\newcommand{\Wfix}{W^{\mathrm{fix}}}
\title{Finite-Tag Discrimination of Positive Spectra: Thermal Euclidean Low-Frequency Fractions and Causal Atom Counts}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\small teller.lin@outlook.com \quad ORCID: 0009-0004-1291-515X}
\date{27 December 2026 (Revision 3, disclosure and self-contained citation update)}

\begin{document}
\maketitle

\begin{abstract}
For a positive compactly supported thermal spectral probability of independently known mass, we consider the worst-case decision between zero spectral weight below a fixed gap and a specified normalized fraction in a separated low-frequency interval. Only physical Euclidean readings of the normalized kernel
$\cosh(s\omega)/\cosh(\beta\omega/2)$ are allowed, at arbitrary times in a fixed interval and with deterministic bounded absolute error. We optimize over at most $m$ readings, including deterministic history-dependent selection and stopping. If the high support is $[g+\Delta,\Omega]$, the low interval is $[0,g]$ (or $[0,g)$), and
$\alpha=\arcosh\bigl(((g+\Delta)^2+\Omega^2-2g^2)/(\Omega^2-(g+\Delta)^2)\bigr)$, then both predetermined and deterministic adaptive designs have exact-data ambiguity $\Theta(e^{-\alpha m})$. With error $\delta\downarrow0$, their negative log ambiguities are asymptotic to
$\alpha\min\{m,\log(1/\delta)/(2\log\log(1/\delta))\}$ along every joint path $m\to\infty$. The converse uses positive normalized pairs obtained from a generalized Vandermonde determinant bound, a null fixed before any adaptive history, and a factorially small discrepancy pair uniform over the entire time interval. A relative averaged-column determinant bound permits the fixed null to be a smooth density without any regularity assumption on the policy. The matching upper bound is a polynomial in $\cosh(h\omega)$ realized exactly by a finite physical time grid. For a second, ground-state causal interface, we consider a positive compact spectrum of independently known oscillator-weighted mass, distinguishing at most $K$ transition frequencies from $K+1$ separated positive-weight frequencies. At sufficiently short times the minimum exact predetermined menu consists of $2K$ distinct readings, with exact positive generalized Gaussian quadrature aliases for every smaller menu, even for arbitrarily clustered tags. On a shrinking observation window $(0,T]$, the optimal maximum-entry absolute separation at that count is $\Theta(T^{4K+1})$ for fixed spacing. Allowing the minimum squared-frequency spacing $\Delta$ to vanish jointly with $T$ at fixed $K$, positive band, and positive weight floor, the sharp separation becomes $\Theta(T^{4K+1}\Delta^{2K})$ uniformly over all feasible joint paths. An exact confluent positive annihilator in the physical sine rows and a positive Gaussian comparator with a Hermite product remainder retain the collision factor; both certificates use the calibrated mass. These are rates for stated spectral classes, not a certification of an interacting quantum-field-theory mass gap or a result for randomized policies; no adaptive causal-tag claim or universal comparison of causal and Euclidean interfaces is made.
\end{abstract}

\section{Introduction and scope}

Finite Euclidean data constrain spectral functions only through a finite family of integral kernels. The resolution-function approach of Backus and Gilbert~\cite{BackusGilbert} is an early formulation of this inverse problem. In thermal lattice calculations, Brandt \emph{et al.}~\cite{Brandt} use a rescaled hyperbolic thermal kernel and regularized linear combinations of Euclidean correlators; the coefficient growth with the number of available time separations is a practical manifestation of ill-conditioning. Hansen, Lupo and Tantalo~\cite{HLT} develop target-smearing methods with uncertainty estimates. Positivity supplies a different form of information: Lawrence~\cite{Lawrence} formulates bounds on spectral functionals by convex optimization using the actual finite-temperature kernel; Abbott \emph{et al.}~\cite{Abbott} develop the positive-measure formulation and its one-sided dual certificates, extremal measures and statistical uncertainty regions. In particular neither positive-measure optimization, atomic extremizers, nor the support-function treatment of noise is new here.

We first study a narrower decision problem. Instead of reconstructing a spectral shape, predicting a smeared response from given readings, or assuming a prescribed sampling grid, we ask how much low-frequency probability can be hidden in \emph{some pair} of positive spectra, one entirely above a specified gap, after optimally selecting a finite number of actual Euclidean tags. The design may depend on earlier exact or noisy replies. The alternative's remaining spectral mass is unconstrained. The distinction between this worst-pair problem and a posterior uncertainty interval at one fixed observed data vector matters. The distinction between actual kernel measurements and access to independent power moments is equally essential.

The motivation arose from an earlier non-paper investigation of minimum spectral mass: in a local thermal generalized free-field setting, a model with a low-mass pole and one with a positive continuous spectrum can match a frozen finite menu of control records and its corresponding calibrations. That investigation did not establish a genuine multiparticle spectral alias within a single strictly interacting theory, or optimal finite-resource resolution; extra restrictions on the spectral family are needed. We use this observation solely to motivate the calibrated spectral-class problem below, whose physical kernel, positive-pair constructions, and resource bounds are stated and proved here independently. The present problem is restricted to normalized compact positive spectral measures, with fixed calibration and gap. Our contributions are a uniform exterior-interpolation bound for the physical thermal rows, a matching realizable design, and their extension to arbitrary deterministic adaptive sampling, including smooth spectra. We do not claim priority for the classical mathematical ingredients, a comprehensive novelty clearance, or an equivalence of the full physical theories that produce such measures.

The common question is what finite physical scalar readings can discriminate within calibrated positive spectral classes. We complement the thermal low-frequency fraction problem by a causal finite-transition-count problem, with a different mass normalization and a shrinking time horizon. The latter has an exact finite-cardinality threshold and a sharp precision scale, established by the physical sine kernel short-time Chebyshev property and positive quadrature. We then determine the joint precision law when the squared-frequency spacing prior shrinks with the causal horizon, without imposing a hierarchy of the two scales. These results concern different hypothesis classes rather than two observations of the same unknown spectral class.

\section{Thermal model and operational thresholds}
\label{sec:model}

Set $B=\beta/2>0$. With overall normalization absorbed into the positive-frequency bosonic commutator spectral measure $r$, take the convention
\begin{equation}
 G(\tau)=\int_{[0,\Omega]}\frac{\cosh((B-\tau)\omega)}{\sinh(B\omega)}\,r(\dd\omega),
 \qquad M_0=G(0)>0.
 \label{eq:thermal}
\end{equation}
This convention agrees with the thermal transform in Ref.~\cite{Lawrence}, up to normalization of $r$. We assume $M_0$ finite and independently known, after any stipulated cutoff. For positive frequencies define $\mu(\dd\omega)=\coth(B\omega)r(\dd\omega)/M_0$. A possible zero-frequency static atom is understood directly in the symmetrized positive measure, without multiplying a singular factor at zero. Writing $s=B-\tau$, the measured normalized functional is then
\begin{equation}
 F_s(\mu)=\int_X k_s(\omega)\,\mu(\dd\omega),\qquad
 k_s(\omega)=\frac{\cosh(s\omega)}{\cosh(B\omega)},\quad 0\le s\le S<B,
 \label{eq:kernel}
\end{equation}
where $X=[0,\Omega]$, $S=B-\tau_{\min}>0$, and $\mu(X)=1$. The mass row $s=B$ is exact and is \emph{not} an allowed measured tag. This is a normalized spectral probability, not an unweighted commutator-density fraction. Conversely, the positive-frequency measure $M_0\tanh(B\omega)\mu(\dd\omega)$ for $\omega>0$, or the corresponding detailed-balance paired nonnegative two-point weights including any static part, realizes this normalization at the level of the generalized spectral representation. We impose no claim of locality, relativistic dispersion, or interacting-QFT realization for an arbitrary such probability.

Fix
\begin{equation}
 0<g<g+\Delta<\Omega,\qquad
 H=[g+\Delta,\Omega],\qquad L=[0,g]\ \text{or}\ [0,g).
 \label{eq:sets}
\end{equation}
The null hypothesis consists of probabilities $\mu$ supported on $H$; the alternative is a probability $\nu$ on $X$ with $\nu(L)\ge w$. The remaining alternative mass can lie anywhere on $X$. We treat separately the class of all Borel probabilities and the class restricted on both sides to smooth nonnegative probability densities (no uniform regularity-norm bound). The fixed model parameters do not vary in our asymptotic limits.

\paragraph{Predetermined tags.}
A finite menu $\mathcal M$ of at most $m$ tags gives $F_{\mathcal M}(\rho)=(F_s(\rho))_{s\in\mathcal M}$. Each observed scalar differs from its true value by at most $\delta\ge0$, without any stochastic assumption. Two measures admit a common reading vector exactly when
\begin{equation}
 \|F_{\mathcal M}(\nu)-F_{\mathcal M}(\mu)\|_\infty\le2\delta.
 \label{eq:box}
\end{equation}
The factor two follows from the triangle inequality and the coordinatewise midpoint. Define
\begin{equation}
 \begin{split}
 W_{\mathcal M}(\delta)&=\sup\{\nu(L):\mu(H)=1,\ \mu,\nu\in\Pp(X),
                    \ \text{\eqref{eq:box} holds}\},\\
 \Wfix_m(\delta)&=\inf_{|\mathcal M|\le m}W_{\mathcal M}(\delta).
 \end{split}
 \label{eq:fixeddef}
\end{equation}
Here and below $\Pp(X)$ denotes the selected probability class.

\paragraph{Deterministic adaptive tags.}
A policy $P$ takes a finite history of actual tags and their observed scalar replies, and either selects a permitted tag or stops. It issues at most $m$ tags, and can depend on the known mass, model parameters, $m$ and $\delta$. No continuity or measurability of its history-to-action map is imposed in this pure deterministic worst-case model. Repetitions and immediate stopping are permitted. Two spectra are compatible for $P$ if there is one transcript (including all tags, replies and terminal stopping event) admissible for both. The respective ambiguities are
\begin{equation}
 \begin{split}
 \Wad_P(\delta)&=\sup\{\nu(L):\mu(H)=1,\ \mu,\nu\in\Pp(X),
                     \ \text{a common admissible transcript for }P\},\\
 \Wad_m(\delta)&=\inf_{P:\,\text{at most }m\text{ queries}}\Wad_P(\delta).
 \end{split}
 \label{eq:addef}
\end{equation}
In particular $\Wad_m\le\Wfix_m$. A compatible pair with low fraction at least $w$ defeats any terminal deterministic decision. Conversely disjoint transcript sets permit a consistency decision; no computational-efficiency claim is imposed. Thus a fraction strictly below the optimized ambiguity is indistinguishable uniformly, and one strictly above it is distinguishable by an appropriate policy whenever such a fraction exists. We make no claim at equality of an infimum or supremum without explicit attainment. For all probabilities and closed $L$, each fixed-menu supremum is achieved by weak compactness and upper semicontinuity of closed-set mass. No analogous compactness is presumed for arbitrary adaptive policies or the smooth class. The thresholds are worst-case ambiguities; larger is harder to distinguish. A value of one need not admit a distinguishable fraction in the allowed range.

\section{Main results and finite bounds}
\label{sec:main}

Use squared-frequency coordinates and the following constants:
\begin{equation}
 \begin{gathered}
 A=(g+\Delta)^2,\quad C=\Omega^2,\quad u=g^2,\quad
 D(x)=\cosh(B\sqrt{x}),\quad D_*=D(C),\\
 \alpha=\arcosh\frac{A+C-2u}{C-A}
        =2\arsinh\sqrt{\frac{A-u}{C-A}}>0.
 \end{gathered}
 \label{eq:geom}
\end{equation}
Let $\T_n$ denote the degree-$n$ Chebyshev polynomial of the first kind. Define
\begin{equation}
 b_n=\frac{2}{1+D_*\cosh(n\alpha)},\qquad
 R_n=e^{S\Omega}\frac{(S\Omega)^{2n}}{(2n)!},\qquad n\ge1 .
 \label{eq:bR}
\end{equation}
For $h=S/n$ put
\begin{equation}
 a_h=\cosh(h(g+\Delta)),\quad b_h'=\cosh(h\Omega),\quad
 \ell_h=\cosh(hg),\quad
 \alpha_h=\arcosh\frac{a_h+b_h'-2\ell_h}{b_h'-a_h}.
 \label{eq:alphah}
\end{equation}
The prime on $b_h'$ distinguishes it from the ambiguity bound $b_n$.

\begin{theorem}[Finite bounds and sharp thresholds]
\label{thm:main}
For either choice of $L$ in \eqref{eq:sets} and either probability class, there exists a constant $K\ge1$ depending only on the fixed model such that for every integer $m\ge1$ and $\delta\ge0$,
\begin{align}
 \Wfix_m(\delta)&\ge b_m,\label{eq:fixfloor}\\
 \Wad_m(\delta)&\ge \frac{1}{D_*\cosh(m\alpha)},\label{eq:adfloor}\\
 \Wad_m(\delta)&\ge b_n
 \quad\text{if }R_n\le\delta/2,\qquad n\ge1,\label{eq:noisefloor}\\
 \Wad_m(\delta)&\le \Wfix_m(\delta)\le
 \min\left\{1,\frac{D_*\bigl[2+2\delta(K n^2)^n\bigr]}{1+\cosh(n\alpha_h)}\right\},
 \quad 1\le n\le m-1.\label{eq:upper}
\end{align}
For general probabilities with closed or strict $L$, \eqref{eq:noisefloor} holds already for $R_n\le\delta$; for strict $L$ interpret it as a supremum bound. In the absence of a permitted $n$ in \eqref{eq:upper}, the upper bound one applies.

For $\diamond\in\{\mathrm{fix},\mathrm{ad}\}$, all $m\ge1$ satisfy
\begin{equation}
 W_m^\diamond(0)=\Theta(e^{-\alpha m}),
 \label{eq:exact}
\end{equation}
where the constants in the two-sided bound are independent of $m$. With $L_\delta=\log(1/\delta)$ and $N_\delta=L_\delta/(2\log L_\delta)$, along every joint path $m\to\infty$, $\delta\downarrow0$ with positive $\delta$,
\begin{equation}
 \frac{\log(1/W_m^\diamond(\delta))}{\min\{m,N_\delta\}}\longrightarrow\alpha .
 \label{eq:joint}
\end{equation}
For $\delta=0$ set $N_\delta=+\infty$ and use \eqref{eq:exact}, including on subsequences of joint paths.
\end{theorem}

These statements separate exact constant-factor sharpness from noisy leading-logarithmic sharpness. They exclude improvement of either asymptotic by deterministic adaptivity, but not a finite-budget or subleading improvement. In particular the lower bound for each fixed $m$ is strictly positive even at zero error.

\section{Uniform exterior interpolation for physical rows}
\label{sec:interp}

Push the measures forward by $x=\omega^2$, write $v=s^2$, and set
\begin{equation}
 K(v,x)=\cosh\sqrt{vx}=\sum_{k=0}^{\infty}\frac{v^kx^k}{(2k)!},
 \qquad f_v(x)=K(v,x)/D(x).
 \label{eq:power}
\end{equation}
The measured rows have $v\in[0,S^2]$ and $f_{B^2}(x)=1$ is the exact mass row. We use $K(v,x)$ only in the proof, not as an independently observable quantity.

\begin{lemma}[Exterior comparison]
\label{lem:point}
Let $v_0<\cdots<v_n$ be distinct nonnegative parameters, and $y_0<\cdots<y_n$ distinct nodes in $[A,C]$. For $0\le z<y_0$, let $M_{ij}=f_{v_i}(y_j)$ and $a_i(z)=f_{v_i}(z)$. Then $\det M>0$ and the unique coefficients $c=M^{-1}a(z)$ satisfy
\begin{equation}
 \operatorname{sign}(c_j)=(-1)^j,qquad
 |c_j|\le \frac{D(y_j)}{D(z)}|\ell_j(z;y)|\le D_*|\ell_j(z;y)|,
 \quad
 \ell_j(z;y)=\prod_{i\ne j}\frac{z-y_i}{y_j-y_i}.
 \label{eq:card}
\end{equation}
If $B^2$ is among the $v_i$, then $\sum_jc_j=1$. The bound is uniform over the distinct row parameters, even as they become arbitrarily close.
\end{lemma}

\begin{proof}
Let $V(t)=\prod_{i<j}(t_j-t_i)$ for an increasing tuple $t$. Truncating \eqref{eq:power} at degree $J\ge n$ and applying finite Cauchy--Binet gives
\begin{equation}
 \det K_J(v_i,y_j)
 =\sum_{0\le k_0<\cdots<k_n\le J}
 \frac{\det(v_i^{k_\ell})\det(y_j^{k_\ell})}{\prod_{\ell=0}^n(2k_\ell)!}.
 \label{eq:CB}
\end{equation}
For any such exponent tuple, the alternant identity identifies
$\det(t_i^{k_\ell})/V(t)$ with the Schur polynomial of partition
$(k_n-n,k_{n-1}-(n-1),\ldots,k_0)$. The numerator and denominator use the same reversal convention. By the semistandard-tableau expansion of a Schur polynomial~\cite{Macdonald}, its coefficients are nonnegative integers: each tableau contributes the product of the variables indexed by its entries. Hence the normalized determinant ratio in \eqref{eq:CB} after division by $V(v)V(y)$ is a sum of nonnegative terms coordinatewise nondecreasing in the ordered nonnegative $y$ tuple. The term $k_\ell=\ell$ is strictly positive, including when a row variable is zero. Entries of $K_J$ converge to $K$ for each tuple, so determinants converge. The normalized determinant factor
\[
 H_v(y)=\frac{\det K(v_i,y_j)}{V(v)V(y)}
\]
is consequently positive and coordinatewise nondecreasing. This comparison is pointwise for distinct tuples and requires no lower determinant magnitude uniform in $v$.

Replace the $j$th node by $z<y_0$ and resort; the replacement tuple is coordinatewise no larger than the original. Its normalized determinant factor cannot increase. The replacement column moves through $j$ transpositions; thus the Cramer numerator for the unnormalized kernel has sign $(-1)^j$. The absolute Vandermonde ratio is $|\ell_j(z;y)|$. After column normalization by $D$, the numerator-to-denominator ratio gains exactly $D(y_j)/D(z)$. This proves \eqref{eq:card}; positivity of the original determinant is preserved under column normalization. If present, the row $v=B^2$ gives $\sum_j c_j=1$ directly.
\end{proof}

We need not only pointwise invertibility but quantitative control of exterior extrapolation. Take the $n+1$ high Chebyshev extrema
\begin{equation}
 r_j^{(n)}=\frac{A+C}{2}-\frac{C-A}{2}\cos\frac{j\pi}{n},
 \quad 0\le j\le n,\qquad n\ge1.
 \label{eq:extrema}
\end{equation}
For $z<A$ define $\alpha(z)=\arcosh((A+C-2z)/(C-A))$. The ordinary cardinal signs at $z$ are $(-1)^j$, and the values of
$\T_n((2x-A-C)/(C-A))$ at the ordered extrema are $(-1)^{n-j}$. Interpolating that degree-$n$ polynomial at $z$ therefore gives exactly
\begin{equation}
 \sum_{j=0}^n |\ell_j(z;r^{(n)})|=\cosh(n\alpha(z)).
 \label{eq:extsum}
\end{equation}
In particular $\alpha(u)=\alpha$. This identity is for a polynomial extrapolation problem in $x$; the comparison lemma is what transfers it to the allowed thermal rows.

\section{Predetermined exact converse}
\label{sec:fixlower}

For a menu with $n\le m$ distinct tags, remove repetitions in the interpolation equations and append the exact mass row. If $n=0$ any low and high probability form an alias of weight one. Otherwise use nodes \eqref{eq:extrema} and the coefficients from Lemma~\ref{lem:point} for a low point $0\le z\le u$. The signed bookkeeping measure
\begin{equation}
 \sigma=\Dirac_z-\sum_{j=0}^n c_j\Dirac_{r_j^{(n)}}
 \label{eq:signed}
\end{equation}
has exactly zero mass and zero integral of every actual row; $\Dirac_x$ here means a Dirac probability in the squared-frequency variable. Its Jordan positive and negative parts have equal mass
\[
 P_0=\sum_{c_j>0}c_j=1+\sum_{c_j<0}|c_j|=\frac{1+\sum_j|c_j|}{2}.
\]
The two hypotheses are actual nonnegative probabilities $\nu=\sigma_+/P_0$, $\mu=\sigma_-/P_0$. The negative part is entirely high, and the positive part has low mass exactly $1/P_0$. Since $\sum_j|c_j|\le D_*\cosh(n\alpha(z))$, choosing $z=u$ gives the lower bound $b_n\ge b_m$ for closed $L$; for strict $L$ take $z\uparrow u$ and use the supremum.

For clarity, the fixed-menu result also holds when both measures must have smooth densities. In the point construction just used, choose an interior $z\in(0,u)$ and perturb the high nodes into the interior of $[A,C]$ with arbitrarily small changes. Replace each Dirac by a unit-mass nonnegative smooth bump with disjoint support in a small neighborhood. For this fixed menu, the matrix of averaged high columns tends to the invertible point matrix as the widths and displacements tend to zero; solve the exact averaged equations against the low column. The coefficients converge to the point coefficients and sum to one exactly because the mass row remains exact. Split the signed bump combination into positive and negative parts and normalize as above. Disjoint supports guarantee the same Jordan-mass formula. The resulting smooth positive probabilities have equal measured rows and low mass arbitrarily close to $1/P_0$. Let the perturbations vanish and $z\uparrow u$. The pushback to $\omega$ is smooth, since all bump supports are strictly positive and interior and the density transforms as $2\omega\,b(\omega^2)$. This proves \eqref{eq:fixfloor}, also at nonzero $\delta$ because exact matches are legal noisy matches. The argument permits widths depending on a fixed menu, so it is not by itself an adaptive converse.

\section{Deterministic adaptivity: a null fixed before querying}
\label{sec:adaptive}

\subsection{Point probabilities}

Set $n=m$ in \eqref{eq:extrema}, abbreviate the nodes by $r_j$, and define
\begin{equation}
 e_j=|\ell_j(u;r)|>0,\qquad T=\sum_j e_j=\cosh(m\alpha),
 \qquad p_j=e_j/T .
 \label{eq:weights}
\end{equation}
Choose the null in advance:
\begin{equation}
 \mu_0=\sum_{j=0}^{m}p_j\Dirac_{r_j}.
 \label{eq:null}
\end{equation}
This null depends only on the model geometry and budget, not on any adaptive path. It is not chosen as the negative part of a path-dependent signed difference.

Now take any deterministic policy, and follow its true noiseless execution on this particular null, recording all queries and replies until stopping. Deduplicate the distinct tags only in the interpolation equations. If there are fewer than $m$ distinct queried tags, add enough distinct legal tags to those equations to reach $m$, possible since $S>0$. These added rows are auxiliary constraints on an alternative, not extra observed replies to the policy. Include the known mass row. Apply Lemma~\ref{lem:point} to this tuple, the fixed nodes $r_j$, and the low point $u$. Define
\begin{equation}
 w_0=1/(D_*T),\qquad
 \nu_0=w_0\Dirac_u+\sum_{j=0}^m(p_j-w_0c_j)\Dirac_{r_j}.
 \label{eq:alt}
\end{equation}
All high weights are nonnegative because $w_0|c_j|\le p_j$, the mass is exactly $w_0+1-w_0\sum_jc_j=1$, and the closed low fraction equals $w_0$. The alternative is fixed after this construction; it is not changed during an experiment. Its readings agree with the reference null at all queried rows.

To prove that these equalities suffice for an adaptive policy, start an execution on $\nu_0$ with true replies. The empty histories coincide. If the histories agree to step $k$, the same deterministic policy selects the same next tag or stops. In the former case, that tag is among those on the previously recorded null path, where the replies coincide exactly. Induction gives identical full transcripts, including repetitions and early stopping, even for discontinuous policies and tests of exact numerical equality. No property of the policy away from this path is needed. Every such transcript is also allowed at every $\delta\ge0$. This proves \eqref{eq:adfloor} for closed $L$ in the general probability class, with a witness for each policy at the stated weight.

\subsection{Fixed smooth supports: a relative averaged-column inequality}
\label{sec:smooth}

One cannot simply smooth the null in \eqref{eq:null} after determining its queried menu. That can change a discontinuous policy's entire path; nor is a perturbation bound for a point matrix uniform when the row parameters coalesce. The following lemma supplies a relative, rather than absolute, estimate for all menus simultaneously.

\begin{lemma}[Uniform averaged-column comparison]
\label{lem:averaged}
Fix $m\ge1$, the reference extrema $r_j$, and the quantities $e_j,T$ from \eqref{eq:weights}. For every $\eta>0$ there exist fixed, ordered, mutually disjoint high intervals $I_j\Subset(A,C)$ and a low interval $J\Subset(0,u)$, and smooth nonnegative unit-mass bumps $b_j,b_L$ supported in them, such that the following holds for \emph{every} ordered tuple $V$ of $m$ distinct legal row parameters plus $B^2$. Set $a(y)=(f_{v_i}(y))_{i=0}^m$ and
\[
 \overline M_j=\int a(y)b_j(y)\dd y,\qquad
 \overline b=\int a(z)b_L(z)\dd z,\qquad
 \overline M=(\overline M_0,\ldots,\overline M_m).
\]
Then $\det\overline M>0$ and $\overline c=\overline M^{-1}\overline b$ satisfies
\begin{equation}
 |\overline c_j|\le(1+\eta)D_*e_j,\qquad
 \sum_{j=0}^m\overline c_j=1 .
 \label{eq:avgc}
\end{equation}
The intervals and bumps can be chosen independently of $V$.
\end{lemma}

\begin{proof}
At $(u;r)$ the finitely many exterior cardinal formulas are continuous and nonzero. Thus we can choose the intervals sufficiently close to those reference points, with one-sided interior intervals near $A,C$, such that
\begin{equation}
 |\ell_j(z;y)|\le (1+\eta)e_j
 \quad (z\in J,\ y_i\in I_i,\ 0\le j\le m).
 \label{eq:width}
\end{equation}
For an explicit width check, let $d=\min_j(r_{j+1}-r_j)>0$ and $d_0=A-u>0$. Choose $\varepsilon<\min(d,d_0,u)/4$ with
$m(2/d_0+4/d)\varepsilon<\log(1+\eta)$.
For $|y_i-r_i|,|z-u|\le\varepsilon$,
\[
 \frac{|\ell_j(z;y)|}{e_j}
 \le\left(\frac{1+2\varepsilon/d_0}{1-2\varepsilon/d}\right)^m
 \le e^{m(2/d_0+4/d)\varepsilon}<1+\eta .
\]
Intervals inside the required neighborhoods can be chosen for each $m,\eta$; no uniform width floor is assumed. Choose unit-integral smooth nonnegative bumps on those intervals.

Let $\dd\Pi(y)=\prod_{j=0}^m b_j(y_j)\dd y_j$. Determinant multilinearity and Fubini give
\begin{equation}
 \det\overline M=\int\det M(V;y)\dd\Pi(y)>0.
 \label{eq:avgdet}
\end{equation}
Every tuple is strictly ordered, and Lemma~\ref{lem:point} gives pointwise positivity. This does not require the determinants to be uniformly bounded away from zero over possible $V$.

Use $\overline M^{(j)}$ for the averaged matrix with column $j$ replaced by $\overline b$ and $M^{(j)}(V;y,z)$ for the corresponding point replacement. Multilinearity again gives
\[
 \det\overline M^{(j)}
 =\iint\det M^{(j)}(V;y,z) b_L(z)\dd z\,\dd\Pi(y).
\]
The variable $y_j$ is ignored by the replaced-column determinant, so its additional unit-mass integration is valid. This is the same high-node product measure that occurs in \eqref{eq:avgdet}. By \eqref{eq:card} and \eqref{eq:width},
\[
 |\det M^{(j)}(V;y,z)|
 \le (1+\eta)D_* e_j\det M(V;y).
\]
Take absolute values outside the integral and integrate the comparison, obtaining
\begin{equation}
 |\det\overline M^{(j)}|
 \le (1+\eta)D_*e_j\det\overline M .
 \label{eq:avgdetbound}
\end{equation}
Cramer's rule and \eqref{eq:avgdet} give the coefficient bound. The mass row of both averaged matrices is exactly the unit-mass row, so the coefficient sum in \eqref{eq:avgc} follows. The proof controls the ratio without ever dividing by a uniform lower bound. No limiting argument in the tag tuple is used.
\end{proof}

\subsection{Smooth reference measure and exact adaptive replay}

With the fixed bumps from Lemma~\ref{lem:averaged}, choose the smooth reference probability before querying:
\[
 \mu_\eta(x)=\sum_{j=0}^m p_j b_j(x).
\]
Its support lies in the high interval. For any deterministic policy, run its true path on this very null, deduplicate and supplement constraints as in the point proof, and apply the lemma to the tuple actually produced. The following density is positive and normalized:
\begin{equation}
 \nu_\eta(x)=w_\eta b_L(x)+\sum_{j=0}^m(p_j-w_\eta\overline c_j)b_j(x),
 \qquad w_\eta=\frac{1}{(1+\eta)D_*T}.
 \label{eq:smoothalt}
\end{equation}
Indeed \eqref{eq:avgc} makes every high coefficient nonnegative and the mass exactly one. Its low fraction is exactly $w_\eta$ even for $L=[0,g)$, since the low bump lies strictly below $u$. It agrees in every actual queried row with the reference null. The densities remain smooth after the change back to $\omega$, as in Section~\ref{sec:fixlower}. The exact history induction for \eqref{eq:alt} applies verbatim. This proves that a \emph{single smooth null fixed before the policy} (for fixed $m,\eta$) works against every deterministic policy, with a policy-dependent alternative. Arbitrarily tight tag clustering, repetition and stopping require no modifications.

Taking $\eta\downarrow0$ in the supremum over legal witnesses for each policy, then taking the infimum over policies, yields \eqref{eq:adfloor} for the smooth class; it also proves the strict-low version for general probabilities. A fixed $\eta=1$ already supplies the desired constant-factor floor with one reference smooth density. No attainment of the limiting weight by a smooth pair is required. In all cases both spectra are fixed on their actual execution, not changed step by step. This is a deterministic adversarial statement, not a prior independent of a randomized seed.

\section{A universal noisy pair with exact mass}
\label{sec:noise}

The exact-path bound decreases with $m$ and cannot alone describe a noise-limited budget. We now construct a pair whose discrepancy is small on the \emph{whole} allowed interval, independently of any menu or policy.

\begin{lemma}[Factorial-tail alias]
\label{lem:tail}
For each integer $n\ge1$ and general probabilities with closed $L$, there exist a high-supported $\mu_n$ and an alternative $\nu_n$ of low fraction at least $b_n$ from \eqref{eq:bR} such that
\begin{equation}
 \sup_{0\le s\le S}|F_s(\nu_n)-F_s(\mu_n)|\le 2R_n.
 \label{eq:tail}
\end{equation}
For strict $L$, pairs with the same discrepancy bound and fractions arbitrarily close to or exceeding $b_n$ exist. For smooth spectra and $R_n\le\delta/2$ the fractions can likewise approach or exceed $b_n$ with a uniform discrepancy at most $2\delta$.
\end{lemma}

\begin{proof}
Fix the $n+1$ high Chebyshev nodes $r^{(n)}$ and a low point $0<z\le u$ (when $L$ is strict choose $z<u$). Apply Lemma~\ref{lem:point} with the exact mass row and $n$ distinct auxiliary row parameters $v_i=i\varepsilon$, $0\le i<n$, for sufficiently small $\varepsilon>0$. The associated measured times are $s_i=\sqrt{v_i}\le S$. The solutions $c_j(\varepsilon)$ are uniformly bounded for the fixed nodes and $z$ by \eqref{eq:card} and sum to one exactly, so have a convergent subsequence as $\varepsilon\downarrow0$.

In each column identity use the divided difference in $v$ on the first $k+1$ auxiliary parameters, for $0\le k<n$. Analyticity in $v$ implies convergence of the divided difference to the $k$th Taylor coefficient at zero, $x^k/((2k)! D(x))$ (equivalently, use the divided-difference integral formula). The finite column sums and bounded converging coefficients allow passage to the limit, yielding
\begin{equation}
 \sum_j c_j=1,\qquad
 \frac{z^k}{D(z)}=\sum_j c_j\frac{(r_j^{(n)})^k}{D(r_j^{(n)})},
 \qquad 0\le k<n .
 \label{eq:confluent}
\end{equation}
Here the mass constraint is retained independently; it is not one of the polynomial numerator constraints. This is an interpolation construction of a pair, not an instruction to estimate derivatives from noisy physical readings.

The normalized positive and negative parts of \eqref{eq:signed}, with these limiting coefficients, give two probabilities with alternative low fraction
$1/P_0\ge2/[1+D_*\cosh(n\alpha(z))]$; the coefficient bound survives passage to the limit. Their signed difference has total variation mass $2$, where our convention is the mass of the absolute signed measure rather than half of this norm. Equation~\eqref{eq:confluent} cancels the first $n$ terms of the physical even cosh series after dividing by $D$. Uniform absolute convergence on the fixed compact domain, $D\ge1$, and the norm bound give
\begin{align*}
 \sup_{s\in[0,S]}\left|\int k_s\,\dd(\nu_n-\mu_n)\right|
 &\le2\sum_{k\ge n}\frac{(S\Omega)^{2k}}{(2k)!}\\
 &\le2 e^{S\Omega}\frac{(S\Omega)^{2n}}{(2n)!}=2R_n .
\end{align*}
The last step bounds the even remainder by the full exponential tail and uses $(2n+j)!\ge(2n)!j!$. Choosing $z=u$ gives $b_n$; taking $z\uparrow u$ gives the strict-low assertion as a supremum bound.

For smooth probabilities, choose a fixed such pair with $z<u$, and replace its atoms by smooth nonnegative unit-mass bumps of sufficiently small widths in the appropriate interiors, moving any high endpoint atoms slightly inward. Both masses remain exactly one and the low fraction is maintained. Uniform continuity of $k_s(\omega)$ jointly on $[0,S]\times X$ shows the sum of perturbations of the two true readings can be made smaller than $\delta$, uniformly for all $s$. With $R_n\le\delta/2$ this leaves a discrepancy of at most $2\delta$. The smooth pair need not preserve weighted moments after this smoothing; the positive noise margin suffices. The final smoothed pair is selected before any policy history. At zero error the exact construction of Section~\ref{sec:smooth} is used instead.
\end{proof}

For any such fixed pair with discrepancy at most $2\delta$, define on the entire permitted interval
\begin{equation}
 Y(s)=\frac{F_s(\mu_n)+F_s(\nu_n)}2.
 \label{eq:midpoint}
\end{equation}
It is an admissible reply in either world, since the individual error functions $Y-F_s(\mu_n)$ and $Y-F_s(\nu_n)$ are bounded by $\delta$. These functions may be fixed before querying, and give consistent replies at repeated tags. Generate the deterministic policy history by using $Y(s)$ at each queried $s$. Induction gives the same history and stopping decision in both worlds, for every policy, because the common reply is defined for all possible tags. No path perturbation is involved in the smooth version. This proves \eqref{eq:noisefloor} and its stronger general-measure version, independent of budget.

\section{Matching upper bound with actual Euclidean times}
\label{sec:upper}

For $1\le n\le m-1$ choose the physical tag grid $s_j=jh$, $h=S/n$, $0\le j\le n$. This includes the thermal midpoint $s=0$ and the permitted endpoint $s=S$, neither of which is the exact mass row. With $y=\cosh(h\omega)$, the identity
\begin{equation}
 \T_j(y)=\cosh(jh\omega)
 \label{eq:physical}
\end{equation}
makes every polynomial in $y$ of degree at most $n$, divided by $D(\omega^2)$, an exact linear combination of these measured rows.

Using \eqref{eq:alphah} define
\begin{equation}
 Z_h(y)=\frac{a_h+b_h'-2y}{b_h'-a_h},\qquad
 P_n(y)=1+\T_n(Z_h(y)),\qquad
 Q_n(\omega)=\frac{P_n(\cosh(h\omega))}{\cosh(B\omega)}.
 \label{eq:stat}
\end{equation}
On all $X$, $Z_h\ge-1$; $1+\T_n(Z_h)\ge0$ both on $[-1,1]$ and on $[1,\infty)$. On $H$ the polynomial is at most $2$, and on $L$ it is at least $1+\cosh(n\alpha_h)$ by monotonicity of $\T_n$ in the positive exterior. Hence
\[
 0\le Q_n\quad\text{on }X,\qquad Q_n\le2\quad\text{on }H,
 \qquad Q_n\ge\frac{1+\cosh(n\alpha_h)}{D_*}\quad\text{on }L.
\]
Nonnegativity on the whole spectral domain prevents cancellation by the unrestricted remaining alternative mass. For fixed model parameters, expansion of the numerator and denominator of the scalar argument of $\arcosh$ in \eqref{eq:alphah} gives
\[
 a_h+b_h'-2\ell_h=(A+C-2u)h^2/2+O(h^4),\quad
 b_h'-a_h=(C-A)h^2/2+O(h^4).
\]
Their ratio tends to $(A+C-2u)/(C-A)>1$, so $\alpha_h=\alpha+O(h^2)$ and $n\alpha_h=n\alpha+O(1/n)$. This expansion estimates a scalar geometric constant; it does not replace the measurement identity \eqref{eq:physical} by a Taylor approximation.

Write $P_n(y)=\sum_{j=0}^n p_j^{(n)}\T_j(y)$ and denote the $\ell^1$ norm in the Chebyshev basis by $\|\cdot\|_{\T}$. The identity $\T_i\T_j=(\T_{i+j}+\T_{|i-j|})/2$ gives submultiplicativity of this norm, even when a repeated index is collected. For the affine polynomial $Z_h$, its norm satisfies
\[
 q=\|Z_h\|_{\T}=
 \frac{a_h+b_h'+2}{b_h'-a_h}\le c n^2,
\]
since $b_h'-a_h\ge(C-A)h^2/2$ by the series for cosh and the numerator is uniformly bounded. With $r=2q+1$, the recurrence $\T_{k+1}=2Z_h\T_k-\T_{k-1}$ gives $\|\T_k(Z_h)\|_{\T}\le r^k$, using $r^2\ge2qr+1$ and the two initial cases. Increasing a fixed $K$ if necessary to absorb the leading 1,
\begin{equation}
 \sum_{j=0}^n|p_j^{(n)}|\le (K n^2)^n .
 \label{eq:coef}
\end{equation}

The statistic formed from observed values $Y_j$ is $\sum_j p_j^{(n)}Y_j$; its deterministic error relative to the integral of $Q_n$ is at most $\delta\sum_j|p_j^{(n)}|$. Null integrals are at most 2, and alternatives of low weight $w$ have integral at least $w(1+\cosh(n\alpha_h))/D_*$. Thus these two possibilities including both noise margins are disjoint whenever
\[
 w>\frac{D_*[2+2\delta(Kn^2)^n]}{1+\cosh(n\alpha_h)}.
\]
The rule compares the statistic with the noisy null upper bound. This establishes \eqref{eq:upper} with the cap at one, including on the smooth and strict-low classes. The resulting policy is predetermined and is an admissible deterministic adaptive policy, so the same upper bound applies to the adaptive optimum.

\section{Matching exact and joint asymptotics}

At $\delta=0$ choose $n=m-1$ for $m\ge2$ in \eqref{eq:upper}. Then $(m-1)\alpha_h=(m-1)\alpha+O(1/m)$, and the upper bound is at most a fixed constant times $e^{-\alpha m}$. Increase that constant to include $m=1$. By \eqref{eq:adfloor} the lower bound is at least $D_*^{-1} e^{-\alpha m}$. The stronger fixed-menu floor and $\Wad_m\le\Wfix_m$ give the same sharp order for both. This proves \eqref{eq:exact}.

For positive $\delta\downarrow0$ and fixed $S\Omega>0$, Stirling's formula gives
\begin{equation}
 -\log R_n=2n\log n+O(n).
 \label{eq:stirling}
\end{equation}
Fix an arbitrary $\xi\in(0,1)$ and set
\[
 n_+=\lceil(1+\xi)N_\delta\rceil,\qquad
 n_-=\min\{m-1,\lfloor(1-\xi)N_\delta\rfloor\}.
\]
Then $-\log R_{n_+}=(1+\xi+o(1))L_\delta$, hence even the smooth margin $R_{n_+}\le\delta/2$ holds eventually. Combine \eqref{eq:adfloor} and \eqref{eq:noisefloor} to obtain the logarithmic upper bound
\begin{equation}
 \log(1/\Wad_m(\delta))\le \alpha\min\{m,n_+\}+O(1).
 \label{eq:logup}
\end{equation}
The stronger of the two positive ambiguity lower bounds is the one with smaller effective degree. Conversely, $n_-\to\infty$ on every joint path, and
\[
 \log\bigl(\delta(Kn_-^2)^{n_-}\bigr)
 =-L_\delta+2n_-\log n_-+O(n_-)
 \le -\xi L_\delta+o(L_\delta).
\]
The error term in \eqref{eq:upper} therefore vanishes for the chosen design, giving
\begin{equation}
 \log(1/\Wfix_m(\delta))\ge\alpha n_- -O(1).
 \label{eq:loglo}
\end{equation}
Set $N_{\mathrm{eff}}=\min(m,N_\delta)$. It diverges. The two elementary comparisons
\[
 \frac{n_-}{N_{\mathrm{eff}}}\ge1-\xi-o(1),
 \qquad
 \frac{\min(m,n_+)}{N_{\mathrm{eff}}}\le1+\xi+o(1)
\]
hold without any restriction on whether $m/N_\delta$ converges. Equations~\eqref{eq:logup}--\eqref{eq:loglo} sandwich both logarithms because $\Wad_m\le\Wfix_m$. Divide, take joint-path liminf and limsup, and send $\xi\downarrow0$. This proves \eqref{eq:joint} including paths in which the order of the time-budget and noise-budget limits alternates. The factor 2 in $N_\delta$ derives from the even cosh factorial and $n^2$-per-degree coefficient bound, not from comparing observations with arbitrary polynomial moments. All statements in Theorem~\ref{thm:main} are proved.

\section{Fixed-menu duality and decision endpoints}

For completeness, the following classical convex representation complements the constructive bounds. It is not the source of their optimized asymptotics.

\begin{proposition}
For all Borel probabilities and closed $L$, writing $k(\omega)=(k_s(\omega))_{s\in\mathcal M}$ for a fixed menu,
\begin{equation}
 W_{\mathcal M}(\delta)=\inf_{\lambda\in\R^{|\mathcal M|}}
 \left[
 \max_{\omega\in H}\lambda\cdot k(\omega)+2\delta\|\lambda\|_1
 +\sup_{\omega\in X}(\mathbf 1_L(\omega)-\lambda\cdot k(\omega))
 \right].
 \label{eq:dual}
\end{equation}
No dual attainment is asserted.
\end{proposition}
\begin{proof}
Integrating the two pointwise inequalities and using \eqref{eq:box} proves the upper bound on the primal value for every $\lambda$. For equality let $d=F_{\mathcal M}(\nu)-F_{\mathcal M}(\mu)$, $0\le t\le\nu(L)$ with the two probabilities otherwise unconstrained except for the null support. The set of $(d,t)$ is compact convex: probabilities on a compact space are weakly compact, the readings are continuous, and closed-set mass is upper semicontinuous. Form the compact convex set of $(d-e,t)$ with $e\in[-2\delta,2\delta]^{|\mathcal M|}$. It contains $(0,0)$ and excludes $(0,W_{\mathcal M}(\delta)+\epsilon)$ for all $\epsilon>0$. Strict finite-dimensional separation from this latter point requires a positive coefficient of $t$. Scale it to one and write the linear functional as $t-\lambda\cdot(d-e)$. Maximizing it separately over each probability and over $e$ gives the right side of \eqref{eq:dual} for this multiplier, strictly below $W_{\mathcal M}(\delta)+\epsilon$. Send $\epsilon\downarrow0$ and use weak duality.
\end{proof}

This is a box-error, two-probability version of the general dual-certificate approach to positive spectral measures~\cite{Lawrence,Abbott}. It is independent of the Chebyshev/Schur mechanism, and we do not apply compact convex duality to adaptive transcript sets.

For fixed $m$ and closed $L$ in the full probability class, $\Wfix_m(\delta)\to\Wfix_m(0)$ as $\delta\downarrow0$. Indeed each fixed-menu limit follows from nested compact feasible pair sets and upper semicontinuity; choose a fixed menu arbitrarily near the exact infimum to bound the limsup, and monotonicity gives the reverse. This proves no corresponding fixed-$m$ continuity assertion for discontinuous adaptive designs. The positive ambiguity floor in Theorem~\ref{thm:main} holds nevertheless.

For a single fixed tag $s<B$, $k_s$ is strictly decreasing for $\omega>0$ because its logarithmic derivative is
$s\tanh(s\omega)-B\tanh(B\omega)<0$. The smallest alternative reading at low mass $w$ is $wk_s(g)+(1-w)k_s(\Omega)$, and the largest null reading is $k_s(g+\Delta)$. Thus for closed $L$ the exact single-tag formula is
\[
 W_{\{s\}}(\delta)=\min\left\{1,
 \frac{k_s(g+\Delta)-k_s(\Omega)+2\delta}{k_s(g)-k_s(\Omega)}\right\}.
\]
The extremal alternative is a mixture at the low endpoint and $\Omega$; its reading is never below the null minimum. For strict $L$ use an approaching low point. This independently illustrates the positive exact ambiguity at fixed budget.

% Insert after the Euclidean fixed-menu duality section and before Discussion.
% Uses the existing Rev1 theorem environments and \dd, \R, \diag, \supp.
% Bibliography additions: see T150_Rev2_causal_integration.md.
\section{A causal interface: finite-menu discrimination of spectral atom count}
\label{sec:causal-spectrum}

The preceding thermal problem concerns the largest low-frequency fraction
that can be hidden in positive spectra with unrestricted support complexity.
A different physical interface and a different choice of hypotheses lead to
a finite exact cardinality threshold. We now consider a ground-state
retarded scalar response in \(0+1\) dimensions, with a known
oscillator-weighted spectral mass and a fixed bound on the number of
coupled transitions. Our aim is still to distinguish two classes of positive
spectra by finitely many \emph{actual} scalar readings, not by direct access
to independent spectral moments. The change of both interface and hypothesis
class is essential.

\subsection{Physical model and decision metric}

Use \(\hbar=1\) and fix
\[
 K\geq 1,\qquad 0<\omega_{\min}<\omega_{\max}<\infty,\qquad
 \Delta_{\mathrm c}>0,\qquad w_*>0,
\]
independently of the observation horizon \(T\). These parameters are local
to this section; in particular \(K\) is the null atom-count bound, not a
constant in the thermal estimates. Consider probabilities \(\nu\) on
\([\omega_{\min},\omega_{\max}]\) with response
\begin{equation}
 G^{\mathrm{ret}}_\nu(t)=2\int
 \frac{\sin(\omega t)}{\omega}\,\nu(\dd\omega),
 \qquad t>0.
 \label{eq:cs-response}
\end{equation}
The null class \(\mathcal N_K\) consists of all such probabilities with
at most \(K\) distinct atoms; neither null spacings nor null weights have a
positive lower bound. The alternative class \(\mathcal A_{K+1}\) consists
of probabilities with exactly \(K+1\) ordered atoms, adjacent gaps at least
\(\Delta_{\mathrm c}\), and each weight at least \(w_*\).
Assume the alternative class is nonempty. A nonempty closed subclass
with the same bounds, for example with prescribed spacings, is equally
permitted.

The positivity and mass constraint in \eqref{eq:cs-response} have a direct
finite-dimensional ground-state realization. If
\(\nu=\sum_{j=1}^n w_j\delta_{\omega_j}\), take a Hamiltonian with a
nondegenerate ground state \(\lvert0\rangle\) of energy zero, excited
states \(\lvert j\rangle\) of energy \(\omega_j\), and the Hermitian
observable
\[
 Q=\sum_{j=1}^{n}\sqrt{w_j/\omega_j}\,
    (\lvert j\rangle\langle0\rvert+\lvert0\rangle\langle j\rvert).
\]
With \(Q(t)=e^{iHt}Qe^{-iHt}\),
\(i\langle0|[Q(t),Q(0)]|0\rangle=G^{\mathrm{ret}}_\nu(t)\).
The retarded response is extended by zero to negative times using the
usual step function, with the sign convention of a perturbation \(-f(t)Q\);
see the linear-response framework of Ref.~\cite{CSKubo}.
The independently calibrated sum rule is
\[
 \sum_j\omega_j|\langle j|Q|0\rangle|^2=1,
 \qquad \|Q\|^2=\sum_j w_j/\omega_j\leq 1/\omega_{\min}.
\]
In particular every positive finite spectrum constructed below is
physically realizable in this model. Uncoupled levels may be added without
changing the response; atom count means the number of distinct coupled
transition frequencies, not the Hilbert-space dimension. The exact mass
row is not inferred from \(G^{\mathrm{ret}}_\nu(0)=0\).

A predetermined menu \(\mathcal M\) consists of actual times in
\((0,T]\). Define
\begin{equation}
 \begin{split}
 d(\mathcal M)&=
 \min_{\substack{\nu\in\mathcal A_{K+1}\\\mu\in\mathcal N_K}}
 \max_{t\in\mathcal M}
 |G^{\mathrm{ret}}_\nu(t)-G^{\mathrm{ret}}_\mu(t)|,\\
 d_m^*(T)&=\sup_{\substack{\mathcal M\subset(0,T]\\|\mathcal M|\le m}}
 d(\mathcal M),
 \end{split}
 \label{eq:cs-distance}
\end{equation}
with distance zero for the empty menu. Repeating a tag gives no further
information in this deterministic error contract. The null is compact
in the weak topology, by parametrizing \(K\) locations and a closed
weight simplex allowing collisions and zero weights. The alternative
is compact by its fixed spacing and weight bounds. The minimum in
\eqref{eq:cs-distance} is therefore attained. For measurements with
coordinatewise absolute error at most \(\delta\), the two true vectors
have a common admissible observation precisely when their maximum-entry
distance is at most \(2\delta\), by the triangle inequality and the
coordinatewise midpoint. Hence uniform discrimination with a fixed menu
is possible if and only if \(d(\mathcal M)>2\delta\).

\begin{theorem}[Sharp causal menu and short-time precision]
\label{thm:cs-main}
For every fixed set of parameters above there is a \(T_0>0\) such that,
for \(0<T\leq T_0\), the following hold.
\begin{enumerate}
 \item For every menu of at most \(2K-1\) positive times in \((0,T]\) and
 every \(\nu\in\mathcal A_{K+1}\), there exists a probability
 \(\mu\in\mathcal N_K\) with exactly \(K\) distinct atoms and identical
 readings on the menu. In particular \(d_m^*(T)=0\) for \(m<2K\).
 \item Every menu of \(2K\) distinct positive times in \((0,T]\) separates
 the classes exactly; the minimum exact fixed-menu size is \(2K\).
 \item For the fixed scaled grid \(\mathcal M_T=\{Ti/(2K):1\leq i\leq2K\}\),
 there are constants \(0<c\leq C<\infty\), independent of \(T\), such that
 \begin{equation}
 cT^{4K+1}\leq d(\mathcal M_T)\leq d_{2K}^*(T)
                 \leq CT^{4K+1}.
 \label{eq:cs-rate}
 \end{equation}
 In fact, for every alternative there is a legal null comparator with
 response discrepancy at most \(CT^{4K+1}\) on the entire window
 \((0,T]\).
\end{enumerate}
The exact statements are uniform over arbitrarily clustered tags,
including times arbitrarily close to zero. The lower constant in
\eqref{eq:cs-rate} is for the specified fixed scaled grid, or may depend
on a different fixed distinct scaled grid; it is not uniform over
collapsing grids.
\end{theorem}

Generalized Gaussian quadrature for Chebyshev systems, the classical
moment-space principal representations, and their numerical construction
are established mathematics~\cite{CSKarlinStudden,CSMaRokhlinWandzura,CSDetteSchorning}.
The atom-count obstruction via moment matrices is also classical.
Related positive line-spectrum number-resolution problems with complex
Fourier data are studied in Ref.~\cite{CSLiuHeAmmari}.
The point here is to verify the requisite properties for the actual
normalized sine kernel uniformly over clustered physical tags, and to
derive the sharp absolute response precision for this fixed-menu contract.

\subsection{Squared-frequency moments and positive ordinary quadrature}

Push the probabilities forward by \(x=\omega^2\), denoting alternative
and null probabilities by \(\rho\) and \(\sigma\), respectively. Write
\(I=[a,b]=[\omega_{\min}^2,\omega_{\max}^2]\),
\(M_j(\rho)=\int_I x^j\,\rho(\dd x)\), and
\(D_j=M_j(\rho)-M_j(\sigma)\). In particular \(D_0=0\).
The alternative squared-frequency spacing is at least
\(d_0=2\omega_{\min}\Delta_{\mathrm c}>0\).

\begin{lemma}[Uniform moment separation]
\label{lem:cs-moments}
For every cross-class pair,
\begin{equation}
 \max_{1\le j\le 2K}|D_j|
 \ \geq\ \gamma:=
 \frac{w_*(d_0/3)^{2K}}{(1+b)^{2K}}>0.
 \label{eq:cs-gamma}
\end{equation}
\end{lemma}
\begin{proof}
Choose a monic polynomial \(p(x)=\prod_{i=1}^K(x-y_i)\) with roots in
\(I\) containing all null atoms, repeating a root if necessary. Then
\(\int p^2\,\dd\sigma=0\). The \(K+1\) open intervals of radius \(d_0/3\)
centered at the alternative nodes are disjoint. At least one interval
contains no root of \(p\); at that alternative node \(p^2\) is at least
\((d_0/3)^{2K}\). Thus
\(\int p^2\,\dd(\rho-\sigma)\geq w_*(d_0/3)^{2K}\).
The sum of the absolute coefficients of \(p^2\) is at most
\(\prod_{i=1}^K(1+|y_i|)^2\leq(1+b)^{2K}\).
Expand the integral in the \(D_j\)'s and use \(D_0=0\).
\end{proof}

Equivalently, the Hankel matrix
\(\mathsf H_K(\rho)=(M_{i+j}(\rho))_{i,j=0}^K\)
has the factorization \(V\diag(w_j)V^{\mathsf T}\) with a square
invertible Vandermonde matrix \(V\) for every alternative,
whereas a null matrix has rank at most \(K\).
The alternative's smallest eigenvalue has a uniform positive minimum
by compactness, and
\(\|\mathsf H_K(\rho)-\mathsf H_K(\sigma)\|_{\mathrm{op}}
\leq (K+1)\max_{1\le j\le 2K}|D_j|\).
Testing on a unit null vector of the null matrix gives a second proof
of a uniform moment gap. Neither proof requires the highest moment
alone to separate every cross-class pair.

\begin{lemma}[Ordinary positive Gaussian comparator]
\label{lem:cs-gauss}
For each alternative \(\rho\), there is a probability
\(\sigma_{\mathrm G}=\sum_{i=1}^K v_i\delta_{y_i}\) with \(K\) distinct
nodes strictly inside the support hull of \(\rho\), \(v_i>0\), and
\[
 M_j(\sigma_{\mathrm G})=M_j(\rho),\qquad 0\le j\le 2K-1.
\]
Its ordered nodes and weights depend continuously on the alternative
parameters. On the compact alternative class their distances from the
band endpoints, their pairwise separations (when \(K>1\)), and their
weights have positive uniform lower bounds.
\end{lemma}
\begin{proof}
The degree-\((K-1)\) polynomial Gram matrix is positive definite:
a nonzero polynomial of degree at most \(K-1\) cannot vanish on the
\(K+1\) distinct positive-weight support points. Thus there is a unique
monic degree-\(K\) polynomial \(p_K\) orthogonal to all polynomials of
degree at most \(K-1\). It has \(K\) distinct roots in the open support
hull. Indeed, if fewer than \(K\) roots there have odd multiplicity,
multiply \(p_K\) by the product of linear factors corresponding to just
these roots. The product has constant sign on the closed support hull
and is nonzero at some support point (the multiplier has no new roots
and \(p_K\) cannot vanish at all \(K+1\) points). Its integral is
nonzero, in contradiction to orthogonality against the multiplier.
Consequently all \(K\) roots are simple and interior, even if the
alternative has atoms at the band endpoints.

Write \(\ell_i\) for the degree-\((K-1)\) Lagrange polynomials of these
roots and set \(v_i=\int\ell_i\,\dd\rho\). Division of a polynomial of
degree at most \(2K-1\) by \(p_K\) gives a quotient of degree at most
\(K-1\) with zero integrated product and a remainder integrated exactly
by these weights. In particular
\(v_i=\int\ell_i^2\,\dd\rho>0\), and the constant row implies
\(\sum_i v_i=1\). The polynomial coefficients are continuous by the
nonsingular Gram solve; the ordered simple roots and the weights by
continuity of roots and the nonsingular interpolation system. The
claimed uniform margins then follow from compactness.
\end{proof}
The first omitted moment of this pair is strictly positive:
\begin{equation}
 M_{2K}(\rho)-M_{2K}(\sigma_{\mathrm G})
       =\int p_K^2\,\dd\rho>0.
 \label{eq:cs-gauss-residual}
\end{equation}
Indeed \(p_K^2\) is monic of degree \(2K\), the lower moments agree,
and it vanishes on the comparator.

\subsection{Cluster-uniform Chebyshev property of the actual sine rows}
\label{subsec:cs-cheb}

Let \(z=t^2\) and define the entire power series
\begin{equation}
 f(z,x)=\sum_{n=0}^{\infty}
       \frac{(-1)^n z^n x^n}{(2n+1)!}
       =\frac{\sin\sqrt{zx}}{\sqrt{zx}},\qquad f(0,x)=1.
 \label{eq:cs-sinc}
\end{equation}
In the pushforward notation,
\(G^{\mathrm{ret}}_\rho(t)=2t\int f(t^2,x)\,\rho(\dd x)\).
For exact \(t>0\) the integral and the response are equivalent data;
for absolute noise their factor \(2t\) must not be dropped.

For distinct ordered tags \(0=z_0<z_1<\cdots<z_J\leq T^2\), set
\begin{equation}
 q_j(x)=(-1)^j(2j+1)!\,[z_0,\ldots,z_j]\,f(\,\cdot\,,x),
 \qquad 0\le j\le J.
 \label{eq:cs-dd}
\end{equation}
The brackets are Newton divided differences in \(z\). For distinct
knots this is an invertible triangular change of the ordered rows,
including each prefix; its unscaled diagonal entry at step \(j\) is
\(1/\prod_{i<j}(z_j-z_i)\). It is a proof transformation, not a new
measurement. The normalized row \(q_0=1\) comes from the known mass.

\begin{lemma}[Uniform normalized row estimates]
\label{lem:cs-dd}
For every fixed integer \(r\geq0\), there is a finite constant \(C_r\)
such that, for \(0<T\leq1\), \(j\leq2K\) and all knots
\(z_i\in[0,T^2]\) with \(z_0=0\), the normalized divided differences,
including their confluent limits, satisfy
\begin{equation}
 \|q_j-x^j\|_{C^r(I)}\leq C_r T^2 .
 \label{eq:cs-Cr}
\end{equation}
No bound on any knot gap is needed.
\end{lemma}
\begin{proof}
For distinct knots the divided-difference recursion applied to
\((1-sz)^{-1}\) gives
\[
 [z_0,\ldots,z_j](1-sz)^{-1}
    =\frac{s^j}{\prod_{i=0}^j(1-sz_i)}.
\]
Expanding in the formal variable \(s\) shows that the divided
difference of \(z^n\) is zero for \(n<j\), and equals the complete
homogeneous polynomial \(h_{n-j}(z_0,\ldots,z_j)\) for \(n\geq j\).
Here \(h_0=1\), and \(h_l\) is the sum of all degree-\(l\) monomials
in \(j+1\) variables. This identity extends polynomially to repeated
knots. Substitution in the entire series \eqref{eq:cs-sinc} gives
\begin{equation}
 q_j(x)=x^j+\sum_{l=1}^{\infty}(-1)^l
 \frac{(2j+1)!}{(2j+2l+1)!}h_l(z_0,\ldots,z_j)x^{j+l}.
 \label{eq:cs-dd-series}
\end{equation}
In the specified box, \(|h_l|\leq\binom{j+l}{j}T^{2l}\).
For any derivative order at most \(r\), the absolute derivative of
\(x^{j+l}\) on \(I\) is at most
\((j+l+1)^r\max(1,b)^{j+l}\), with derivatives above its degree zero.
Thus the sum of the derivative bounds for \(l\geq1\) is at most
\[
 T^2\sum_{l\geq1}
 \frac{(2j+1)!\binom{j+l}{j}(j+l+1)^r
             \max(1,b)^{j+l}}{(2j+2l+1)!},
\]
finite uniformly in \(j\leq2K\). This proves normal convergence,
justifies the series computation, and supplies the continuous
confluent extension in the knots. At repeated knots it is also the
usual Hermite divided difference, by continuity; at all-zero knots
one has \(q_j=x^j\). No inverse-gap estimate enters
\eqref{eq:cs-Cr}.
\end{proof}

For \(j\leq2K\) let \(W_j(x)=\det(q_l^{(i)}(x))_{i,l=0}^j\).
The monomial Wronskian is upper triangular with diagonal \(i!\), so
\eqref{eq:cs-Cr} for \(r=2K\) and determinant multilinearity imply
\begin{equation}
 W_j(x)=\prod_{i=0}^j i!+O(T^2)>0,
 \label{eq:cs-wronskians}
\end{equation}
simultaneously on the whole closed band for every prefix and every
knot tuple, for sufficiently small \(T\). The constants in the remainder
are independent of knot gaps. In particular, this is not a sign
inference from an unnormalized determinant that may itself vanish
arbitrarily rapidly as knots cluster.

We recall the zero-count implication to make the Chebyshev assertion
explicit. For an ordered smooth family \(u_0,\ldots,u_j\) with all initial
Wronskians nonzero, \(u_0\) has no zeros. Dividing each function by
\(u_0\) and differentiating the remaining \(j\) functions gives initial
Wronskians
\[
 W\big((u_1/u_0)',\ldots,(u_i/u_0)'\big)
   = W(u_0,\ldots,u_i)/u_0^{i+1},\qquad 1\le i\le j.
\]
This follows from multiplication of all columns by \(u_0\) and the
product rule, followed by expansion along the constant first column.
Induction on the family size and Rolle's theorem with multiplicities
show that a nonzero combination of the first \(j+1\) functions has at
most \(j\) zeros counting multiplicity on the closed interval. Division
preserves zeros and a nonconstant quotient's derivative has at least
one fewer zero counted with multiplicity, including the endpoint
contributions. A nonzero constant quotient has no zeros; linear
independence follows from the nonzero Wronskians. In our analytic
family the zero multiplicities are well defined.

Therefore \(q_0,\ldots,q_J\), for \(J\leq2K\), form an extended complete
Chebyshev system on \(I\). The invertible prefix transformation
\eqref{eq:cs-dd} transfers the zero count to the actual ordered sine
rows with their mass row. The estimate also covers Hermite limits for
confluent knots; if a measurement is repeated it does not in fact
supply a derivative row, and the duplicate is removed from the menu.

\subsection{Exact positive aliases below the threshold}
\label{subsec:cs-alias}

Take a menu of \(2K-1\) distinct positive times, including the known
mass as the first row. There are exactly \(2K\) functions
\(q_0,\ldots,q_{2K-1}\). The classical lower principal representation
of an interior moment point for \(2K\) Chebyshev functions has \(K\)
interior nodes; the upper one instead has \(K-1\) interior nodes
and both endpoints~\cite{CSKarlinStudden,CSDetteSchorning}.
For the index count, each endpoint contributes one half.
To check that the discrete alternative has an interior moment point,
consider the cone generated by the curve of these \(2K\) functions.
It is full-dimensional by the Chebyshev evaluation determinant,
and closed because \(q_0=1\) and its unit-mass section is compact.
A boundary point from an alternative would admit a nonzero supporting
functional, represented by a generalized polynomial \(h\) in these
functions with \(h\geq0\) on \(I\) and \(\int h\,\dd\rho=0\).
The \(K+1\) positive atoms would be zeros of \(h\), with at least double
multiplicity at interior atoms. If \(e\leq2\) atoms are endpoints,
the total zero count would be at least \(2(K+1-e)+e\geq2K\),
contradicting the bound \(2K-1\). Thus the lower principal
representation is the relevant classical one even at endpoint
alternatives.

We give a direct local construction for the atomic alternatives, without
invoking a generalized Gaussian existence theorem formulated only for
a continuous positive integration weight. It also proves the required
uniformity when the alternative is constrained by fixed spacings or
weights.

\begin{lemma}[Uniform positive generalized Gaussian comparator]
\label{lem:cs-ggauss}
For sufficiently small \(T>0\), for every alternative \(\rho\) and every
\(2K-1\) distinct positive tags at most \(T\), there are \(K\) distinct
interior nodes \(y_i\) and positive weights \(v_i\) satisfying
\[
 \sum_{i=1}^K v_i q_j(y_i)=\int q_j(x)\,\rho(\dd x),
 \qquad 0\leq j\leq2K-1.
\]
In particular \(\sum_i v_i=1\).
\end{lemma}
\begin{proof}
Use local coordinates \(p=(y_1,\ldots,y_K,v_1,\ldots,v_K)\)
and write
\[
 H_j(p,z,\rho)=\sum_{i=1}^K v_i q_j(y_i)
                    -\int q_j(x)\,\rho(\dd x).
\]
At the all-zero knot tuple \(z=0\), \(q_j=x^j\), and
\(H(p_{\mathrm G}(\rho),0,\rho)=0\) for the ordinary Gaussian
solution of Lemma~\ref{lem:cs-gauss}.
At that point the Jacobian \(J_\rho\) with respect to \(p\) has
node columns \((v_i j y_i^{j-1})_{j=0}^{2K-1}\) (zero entries at
\(j=0\)) and weight columns \((y_i^j)_{j=0}^{2K-1}\).
A left null vector would specify a polynomial of degree at most
\(2K-1\) vanishing together with its derivative at all \(K\) distinct
nodes, since \(v_i>0\). The polynomial would be zero. Hence \(J_\rho\)
is invertible, with its inverse norm bounded uniformly by compactness
and continuous dependence of the ordinary Gaussian solutions.

Choose a common radius \(r_0>0\) such that each closed
\(p\)-ball centered at \(p_{\mathrm G}(\rho)\) of this radius lies
in the ordered, positive-weight, strictly interior-node region.
This is possible by the uniform margins in Lemma~\ref{lem:cs-gauss}.
Fix an induced finite-dimensional norm. By uniform continuity
of the monomial Jacobian on these compact neighborhoods, shrink
\(r_0\) so that throughout each such ball
\(\|I-J_\rho^{-1}\partial_pH(p,0,\rho)\|\leq1/4\).
The uniform \(C^1\) estimate \eqref{eq:cs-Cr}, together with bounded
weights and inverse Jacobians, permits \(T\) small enough that
simultaneously
\[
 \|I-J_\rho^{-1}\partial_p H(p,z,\rho)\|\leq1/2,\qquad
 \|J_\rho^{-1}H(p_{\mathrm G}(\rho),z,\rho)\|\leq r_0/2 .
\]
The second bound uses the exact \(z=0\) root and the uniform
\(O(T^2)\) estimate on the center residual. Hence
\(p\mapsto p-J_\rho^{-1}H(p,z,\rho)\) is a contraction of the closed ball
into itself. Its fixed point solves the entire-series equations
exactly and is \(O(T^2)\) from the ordinary solution, uniformly
in \(z\) and \(\rho\). All nodes and weights are legal by the choice
of ball. The \(j=0\) equation fixes the total weight to one.
\end{proof}

Using the inverse row transformation, the quadrature in
Lemma~\ref{lem:cs-ggauss} matches every measured integral of \(f\),
and consequently every actual retarded response. A shorter menu
can be padded to \(2K-1\) distinct tags by adding unused times in
\((0,T]\), and the constructed comparator matches the original
menu after restricting the equalities. Exact positivity and exactly
\(K\) distinct nodes hold even for these shorter menus. No added
tag or derivative is presumed to have been measured. The alternative
itself is never moved; any fixed spacing or weight prior, including
a saturated band, is respected. The square-root map returns the null
nodes to the original physical frequency band. This proves the
first assertion of Theorem~\ref{thm:cs-main}.

\subsection{Exact sufficiency and sharp maximum-entry precision}

Suppose a null and an alternative give identical readings at \(2K\)
distinct times in the uniform small-\(T\) interval. Their signed
difference in \(x\) has support on at most \(2K+1\) distinct points,
say \(n\) after cancellations. It integrates the mass row and all
\(2K\) sensing rows to zero. The first \(n\) functions of the
transformed system have a nonsingular evaluation matrix at these
\(n\) points: singularity would give a nonzero combination vanishing
at \(n\) distinct points, contradicting the Chebyshev zero count.
Thus the signed coefficients all vanish. This contradicts the different
atom counts, and proves the exact sufficiency statement. Signed
coefficients occur here only in the proof of injectivity on differences
of two legal positive spectra.

For quantitative separation on an explicit physical grid, take fixed
distinct \(u_i\in(0,1]\), \(i=1,\ldots,2K\), and \(t_i=T u_i\);
in particular one may take \(u_i=i/(2K)\). For every cross-class pair
the actual response difference \(R_i\) has the expansion
\begin{equation}
 \begin{split}
 R_i&=G^{\mathrm{ret}}_\rho(Tu_i)-G^{\mathrm{ret}}_\sigma(Tu_i)
      =\sum_{j=1}^{2K} A_{ij} T^{2j+1}D_j + e_i,\\
 A_{ij}&=\frac{2(-1)^j u_i^{2j+1}}{(2j+1)!},
 \qquad \|e\|_\infty\leq C_1 T^{4K+3},
 \end{split}
 \label{eq:cs-grid}
\end{equation}
where the bound follows from \(|D_j|\leq2b^j\) and, for \(T\leq1\),
one may use \(C_1=4\sum_{j\geq2K+1} b^j/(2j+1)!\).
The matrix \(A\) is fixed and invertible: factor row powers \(u_i^3\),
then the Vandermonde on \(u_i^2\) with powers \(0,\ldots,2K-1\),
and nonzero column factors \(2(-1)^j/(2j+1)!\).
With \(D=(D_1,\ldots,D_{2K})^{\mathsf T}\), apply the induced
maximum norm and Lemma~\ref{lem:cs-moments} to obtain
\begin{align}
 \|R\|_\infty
 &\geq \frac{\|\diag(T^3,T^5,\ldots,T^{4K+1})D\|_\infty}
              {\|A^{-1}\|_\infty}-C_1 T^{4K+3} \notag\\
 &\geq \frac{\gamma T^{4K+1}}{\|A^{-1}\|_\infty}
              -C_1 T^{4K+3}
 \geq \frac{\gamma}{2\|A^{-1}\|_\infty} T^{4K+1}.
 \label{eq:cs-separation-lower}
\end{align}
The last step shrinks \(T_0\) if necessary. This is uniform over
all legal pairs, including null node collisions and \(T\)-dependent
spectra. The inverse is that of the actual fixed scaled sine-tag
matrix with its uniform Taylor remainder, not a presumed moment
oracle. In particular the factor \(2t\) in the physical response
adds one power of \(T\) compared with a different error contract
on the normalized sinc integrals.

For the matching upper bound choose, for any alternative, the ordinary
polynomial Gaussian comparator of Lemma~\ref{lem:cs-gauss}.
It is independent of \(T\) and of the menu. Since it cancels moments
through \(2K-1\), for \(0<t\leq T\leq1\) its discrepancy obeys
\begin{equation}
 |G^{\mathrm{ret}}_\rho(t)-G^{\mathrm{ret}}_{\sigma_{\mathrm G}}(t)|
 \leq 4T^{4K+1}\sum_{j\geq2K}\frac{b^j}{(2j+1)!}.
 \label{eq:cs-separation-upper}
\end{equation}
This proves a universal window upper bound using legal positive spectra
of exactly the calibrated mass; it is not a choice of independent
Taylor coefficients. The first nonzero coefficient for this pair
is \(2\int p_K^2\,\dd\rho/(4K+1)!\), by
\eqref{eq:cs-gauss-residual} and the even index \(2K\).
The ordinary comparator need not match exact finite tags: that required
the generalized comparator in Lemma~\ref{lem:cs-ggauss}.

Taking the pair minimum and menu supremum in
\eqref{eq:cs-separation-lower}--\eqref{eq:cs-separation-upper}
finishes Theorem~\ref{thm:cs-main}. In particular deterministic
absolute errors \(o(T^{4K+1})\) permit uniform discrimination with the
specified \(2K\)-tag scaled menu, while errors much larger than
\(T^{4K+1}\) admit ambiguity even on the full time window.
The bounds do not compute an optimal leading constant.

\subsection{Three versus two transitions and comparison of interfaces}

A concrete example from the preliminary investigation, reproduced in full here without relying on any external record, has frequencies \(1,3,5\) with oscillator-weighted
probabilities \(21/64,81/128,5/128\), versus \(2,4\) with
probabilities \(3/4,1/4\).
Both sets are positive and normalized. In squared-frequency coordinates
the moment lists through degree four are
\[
 \begin{array}{c|rrrrr}
 &M_0&M_1&M_2&M_3&M_4\\ \hline
 (1,9,25)&1&7&76&1072&19411\\
 (4,16)&1&7&76&1072&16576
 \end{array}
\]
and \(p_2(x)=(x-4)(x-16)\) is orthogonal to \(1,x\) under
the three-node measure. The two-node measure is its ordinary Gaussian
quadrature, and the first omitted moment difference is \(2835\).
The physical response difference is therefore
\[
 G^{\mathrm{ret}}_3(t)-G^{\mathrm{ret}}_2(t)
  = \frac{2\cdot2835}{9!}t^9+O(t^{11})
  = \frac{t^9}{64}+O(t^{11}).
\]
Here the example lies in the causal contract when the band includes
\([1,5]\), the alternative spacing bound is at most \(2\), and
\(w_*\leq5/128\). It illustrates the near-alias mechanism, not exact
equality for a given three-tag menu. The theorem treats arbitrary
fixed feasible \(K\) and priors; for \(K=2\) it supplies exact
three-tag aliases by choosing the null to fit the tags, and sharp
\(T^9\) worst-case separation with four scaled tags.

Both the causal and the thermal Euclidean sections concern finite
physical readings of compact positive spectral probabilities with an
independently known mass. Their resource answers differ because the
measured kernels, hypotheses, and limits differ. In the thermal
problem, the normalization is \(M_0=G(0)\) of the Euclidean
correlator and the null is characterized by support above a fixed
gap, not bounded atom count. Even at zero error the largest hidden
low-frequency fraction remains positive at every finite tag budget;
Theorem~\ref{thm:main} gives its exponential decay with budget
and a logarithmic noisy saturation law at fixed allowed time interval,
including deterministic adaptivity. Here the causal mass is the
oscillator-weighted sum rule, the hypotheses have finite atom counts
with fixed separation and positive minimum alternative weight, and the
horizon shrinks at fixed atom-count bound. There is a finite exact tag
threshold and a polynomially shrinking absolute precision scale.
These are distinct decision problems, not a comparison of two
interfaces for the same unknown spectral class.

There is no claim that causal detection is universally superior to
Euclidean detection, no analytic-continuation equivalence of their
finite-error data, and no causal adaptive-tag theorem here. The
constants in Theorem~\ref{thm:cs-main} require fixed \(K\), positive
band, fixed alternative spacing and weight bounds, and independently
known mass. They do not assert a joint growing-\(K\) or shrinking-gap
law, unknown-mass discrimination, shot complexity, or reconstruction
of individual frequencies and weights. The finite-level susceptibility
realization is not a construction of a general interacting quantum
field theory.

% T150 Revision 3: insert immediately after causal-spectrum.tex, before Discussion.
% Author: Lin Tao, Independent Researcher, Shanghai, China.
% Requires only the existing Rev2 preamble and the bibliography patch in
% integration-guide.md. All labels in this inclusion have prefix cu-.
\section{Collision-uniform causal atom-count discrimination}
\label{sec:cu-main}

The causal model of Section~\ref{sec:causal-spectrum} has a fixed
positive separation prior. We now ask how the physical absolute
precision changes when this prior itself tends to zero, with no
relation assumed between the collision scale and the observation
horizon. A direct substitution of a shrinking moment gap into
\eqref{eq:cs-separation-lower} does not suffice: the positive
term is of order $T^{4K+1}\Delta^{2K}$, whereas the additive
tail there is of order $T^{4K+3}$ independently of $\Delta$.
The fixed-spacing compactness argument in Lemma~\ref{lem:cs-ggauss}
also supplies no collision-uniform inverse-Jacobian bound.
We instead construct an exact, nonnegative generalized polynomial
in the measured sine rows, and use an ordinary positive Gaussian
comparator with its exact Hermite product remainder. Both
certificates retain the vanishing collision factor.

\subsection{Calibrated model and joint resource law}
\label{subsec:cu-model}

Fix $K\ge1$, $0<\omega_{\min}<\omega_{\max}<\infty$, and
$0<w_*\le1/(K+1)$. Work in squared-frequency coordinates
$x=\omega^2\in I=[a,b]=[\omega_{\min}^2,\omega_{\max}^2]$.
Write $m=2K$. All of these parameters are local to the causal
problem. In particular, the variable $\Delta$ in this section
is a \emph{squared-frequency} spacing, not the thermal gap in
Section~\ref{sec:model} or the frequency spacing
$\Delta_{\mathrm c}$ of Section~\ref{sec:causal-spectrum}.
The two frequency coordinates are bi-Lipschitz on the fixed
positive band, but their numerical spacings are different.

For $0<\Delta\le(b-a)/K$ define the alternative class
\begin{equation}
 \mathcal A_\Delta
 =\left\{\rho=\sum_{i=0}^K w_i\delta_{x_i}:
 \begin{array}{l}
 a\le x_0<\cdots<x_K\le b,\quad x_{i+1}-x_i\ge\Delta,\\
 w_i\ge w_*,\quad \sum_{i=0}^K w_i=1
 \end{array}\right\}.
 \label{eq:cu-alt}
\end{equation}
The null $\mathcal N_K$ consists of mass-one positive measures on
$I$ with at most $K$ distinct atoms; neither its weights nor its
spacings are bounded below. The alternative is nonempty exactly
when the weight and spacing feasibility conditions just stated
hold. Indeed, necessity follows by summing weights and gaps, and
sufficiency by the equal-weight cluster $x_i=a+i\Delta$.
We include both saturated constraints and both band endpoints.

The actual response, with the independently calibrated oscillator
mass equal to one, is
\begin{equation}
 G_\rho(t)=\int_I F_t(x)\,\rho(\dd x),
 \quad F_t(x)=\frac{2\sin(t\sqrt{x})}{\sqrt{x}}
             =2t f(t^2,x),\quad
 f(z,x)=\sum_{n=0}^{\infty}\frac{(-1)^n z^n x^n}{(2n+1)!}.
 \label{eq:cu-response}
\end{equation}
This is precisely \eqref{eq:cs-response} after the pushforward,
not an independently measurable moment sequence. The known mass
row is $f(0,x)=1$, not a measurement of $G_\rho(0)=0$.
For every finite law with mass-one weights $w_j$ and frequencies
$\omega_j=\sqrt{x_j}$, the realization already given in
Section~\ref{sec:causal-spectrum} has ground energy zero,
excited energies $\omega_j$, and Hermitian observable
$Q=\sum_j\sqrt{w_j/\omega_j}
 (|j\rangle\langle0|+|0\rangle\langle j|)$.
Thus $i\langle0|[Q(t),Q(0)]|0\rangle=G_\rho(t)$,
$\sum_j\omega_j|Q_{j0}|^2=1$ and
$\|Q\|^2=\sum_j w_j/\omega_j\le1/\omega_{\min}$.
All positive comparators below are legal in this actual model.

For predetermined menus $\mathcal M\subset(0,T]$ set
\begin{equation}
 \begin{split}
 d(\mathcal M,\Delta)&=
 \min_{\rho\in\mathcal A_\Delta,\,\sigma\in\mathcal N_K}
 \max_{t\in\mathcal M}|G_\rho(t)-G_\sigma(t)|,\\
 d_m^*(T,\Delta)&=\sup_{\substack{\mathcal M\subset(0,T]\\
                                      |\mathcal M|\le m}}
 d(\mathcal M,\Delta).
 \end{split}
 \label{eq:cu-distance}
\end{equation}
The distance of the empty menu is zero. At each positive $\Delta$,
the alternative is compact; the null is compact by its
$K$-slot parametrization with a closed simplex allowing zero
weights and coincident locations. Continuity of the actual
kernel thus gives the pairwise minima. Coordinatewise
deterministic absolute error $\delta_{\mathrm{obs}}$ is imposed
on $G$ itself. As in \eqref{eq:cs-distance}, two true records
admit a common observed vector if and only if their
maximum-entry distance is at most $2\delta_{\mathrm{obs}}$.
Therefore a given menu permits uniform discrimination precisely
when $d(\mathcal M,\Delta)>2\delta_{\mathrm{obs}}$.

For any legal alternative, introduce its positive ordinary
Gaussian residual
\begin{equation}
 E(\rho)=\min_{\substack{p\in\R[x]\ \mathrm{monic}\\\deg p=K}}
                 \int_I p(x)^2\,\rho(\dd x).
 \label{eq:cu-residual}
\end{equation}
It is strictly positive because no monic degree-$K$ polynomial
vanishes on all $K+1$ positive atoms.

\begin{theorem}[Joint short-time and collision precision]
\label{thm:cu-main}
Let $u_i=i/m$, $i=1,\ldots,m$, and
$\mathcal M_T=\{Tu_i:1\le i\le m\}$.
There exist $T_0,c,C>0$, depending only on $K,I,w_*$, such
that for every $0<T\le T_0$ and every feasible $\Delta>0$,
\begin{equation}
 cT^{4K+1}\Delta^{2K}\le d(\mathcal M_T,\Delta)
 \le d_m^*(T,\Delta)\le CT^{4K+1}\Delta^{2K}.
 \label{eq:cu-rate}
\end{equation}
More specifically, there are $c_1,C_1>0$ independent of
the alternative nodes and weights, $T$ and $\Delta$, for which
\begin{equation}
 \begin{split}
 c_1 T^{4K+1}E(\rho)
 &\le \inf_{\sigma\in\mathcal N_K}
       \max_{t\in\mathcal M_T}|G_\rho(t)-G_\sigma(t)|\\
 &\le C_1 T^{4K+1}E(\rho).
 \end{split}
 \label{eq:cu-profile}
\end{equation}
In the upper bound a single legal ordinary Gaussian comparator
for each alternative works on the entire window $(0,T]$.
In particular \,\eqref{eq:cu-rate} holds along all joint paths,
including $\Delta$ smaller than every power of $T$. It also
holds if the alternative minimum adjacent spacing is required
to equal $\Delta$ rather than merely exceed or equal it.
\end{theorem}

\subsection{A confluent positive annihilator in the actual sine rows}
\label{subsec:cu-annihilator}

We use the normalized Newton rows of \eqref{eq:cs-dd}.
For $0=z_0<z_1<\cdots<z_m\le T^2$, set
\begin{equation}
 q_j(x)=(-1)^j(2j+1)![z_0,\ldots,z_j] f(\,\cdot\,,x),
 \qquad j=0,\ldots,m,\quad q_0=1 .
 \label{eq:cu-q}
\end{equation}
Brackets denote ordinary divided differences in the indicated
variable with the continuous Hermite extension at repeated knots.
For distinct $z$ knots this is an invertible triangular
prefix transformation of the sine rows and mass. The physical
cost of this transformation is treated below, not assumed
uniform in the knot gaps.

Let $h_l$ denote the complete homogeneous polynomial of degree
$l$ in the supplied knots, with $h_0=1$. For $n\ge r$,
$[s_0,\ldots,s_r]x^n=h_{n-r}(s_0,\ldots,s_r)$, and this
difference is zero for $n<r$. Indeed, taking the divided
difference of $(1-vx)^{-1}$ gives
$v^r/\prod_{i=0}^r(1-vs_i)$; compare coefficients of $v$.
The polynomial identity extends to all confluence patterns.
Equivalently, the Hermite--Genocchi formula expresses an
order-$r$ difference of a smooth function as the integral of
its $r$th derivative at convex combinations of the knots,
over the simplex of volume $1/r!$. This also covers
the endpoints of the closed interval and repeated knots.

Applying the monomial identity first in time gives
\begin{equation}
 q_j(x)=x^j+\sum_{l\ge1}(-1)^l
 \frac{(2j+1)!}{(2j+2l+1)!}
 h_l(z_0,\ldots,z_j)x^{j+l}.
 \label{eq:cu-series}
\end{equation}

\begin{lemma}[Uniform normalized spatial differences]
\label{lem:cu-dd}
For all $0<T\le1$, $0\le j,r\le m$, time knots in $[0,T^2]$
with $z_0=0$, and spatial knots $s_0,\ldots,s_r\in I$,
including arbitrary repetitions, put $B_0=\max(1,b)$ and
\begin{equation}
 Q_0=\max_{0\le j,r\le m}
 \sum_{\substack{l\ge1\\j+l\ge r}}
 \frac{(2j+1)!}{(2j+2l+1)!}
 \binom{j+l}{j}\binom{j+l}{r}B_0^{j+l}.
 \label{eq:cu-Q}
\end{equation}
Then $0<Q_0<\infty$ and
\begin{equation}
 \left|[s_0,\ldots,s_r]q_j-[s_0,\ldots,s_r]x^j\right|
 \le Q_0T^2 .
 \label{eq:cu-dd}
\end{equation}
\end{lemma}
\begin{proof}
The complete homogeneous polynomials obey
$|h_l(z_0,\ldots,z_j)|\le\binom{j+l}{j}T^{2l}$.
A spatial monomial difference of degree $j+l\ge r$ is at most
$\binom{j+l}{r}B_0^{j+l-r}$ in absolute value. The remaining
terms with $j+l<r$ vanish. Substituting into
\eqref{eq:cu-series} and using $T^{2l}\le T^2$ for $l\ge1$
gives \eqref{eq:cu-dd}; the factorial denominator proves
convergence. For distinct knots the differences are finite
linear combinations of evaluations. The normally convergent
polynomial expressions extend continuously to all knots
(and agree there with the simplex formula), so the computation
is valid with arbitrary confluence. In particular no
inverse-gap estimate in the time or spatial variables is used.
\end{proof}

Let $M_0=(2B_0)^m$, $n=m+1$, and
\begin{equation}
 D_0=n!\,n(M_0+1)^{n-1},\qquad
 T_0=\min\{1,(2D_0Q_0)^{-1/2},Q_0^{-1/2}\}.
 \label{eq:cu-T0}
\end{equation}
This is a sufficient, deliberately unoptimized threshold.
For any ordered list of up to $m+1$ spatial knots the square
matrix with successive prefix differences of the monomial
columns $1,x,\ldots$ is upper triangular with diagonal one;
each entry is bounded by $M_0$. By Lemma~\ref{lem:cu-dd},
the corresponding normalized $q$ matrix differs entrywise
by at most $Q_0T^2$. Expanding its determinant over permutations
and telescoping each product shows that the determinant error
from one is at most $D_0Q_0T^2$ (this also dominates the
bounds for every smaller square prefix). Thus each such
determinant lies in $[1/2,3/2]$ when $T\le T_0$.
The bound applies even to an unsorted tuple, since the
differences are symmetric in their knots.

In particular, setting all spatial knots equal to $x$ makes
row $r$ equal to $q_j^{(r)}(x)/r!$. The prefix Wronskians therefore
remain strictly positive throughout $I$, uniformly over the time
knots, confirming the ECT property and the closed-band
zero count established in Section~\ref{subsec:cs-cheb}.
The normalized determinants stay nonzero even at confluence;
this is not a claim that the raw evaluation determinant
has a lower bound independent of node gaps. With distinct actual
tags, the prefix transformation preserves the ECT property.
Repeated physical tags do not provide derivative observations.

\begin{lemma}[Positive annihilator with exact product factor]
\label{lem:cu-ann}
For every $\sigma\in\mathcal N_K$ and $0<T\le T_0$ there
exist a monic degree-$K$ polynomial $p$ vanishing on its
support and a generalized polynomial $H=\sum_{j=0}^m c_jq_j$
such that
\begin{equation}
 c_m=1,\quad\sum_{j=0}^m|c_j|\le H_*:=1+2m\,m!(M_0+1)^m,
 \qquad \tfrac13p(x)^2\le H(x)\le3p(x)^2\quad(x\in I).
 \label{eq:cu-ann}
\end{equation}
In particular $H$ is nonnegative and $\int H\,\dd\sigma=0$.
\end{lemma}
\begin{proof}
Select $K$ roots $y_1,\ldots,y_K$ in $I$ containing every
actual null node. Pad the list if necessary with repetitions
of a null node or arbitrary points of $I$.
Write $p(x)=\prod_{i=1}^K(x-y_i)$ and let
$s=(s_0,\ldots,s_{m-1})=(y_1,y_1,\ldots,y_K,y_K)$.
These knots can have multiplicities greater than two and
can be endpoints. Define the matrices
\begin{equation}
 U=\big([s_0,\ldots,s_r]q_j\big)_{r,j=0}^{m-1},
 \qquad
 V(x)=
 \begin{pmatrix}
  ([s_0,\ldots,s_r]q_j)_{\substack{0\le r<m\\0\le j\le m}}\\
  ([s_0,\ldots,s_{m-1},x]q_j)_{0\le j\le m}
 \end{pmatrix}.
 \label{eq:cu-matrices}
\end{equation}
Both are of the normalized prefix type just bounded:
$\det U,\det V(x)\in[1/2,3/2]$, even if $x=s_l$.
Define $H(x)$ by replacing the final row of $V(x)$ by
$(q_0(x),\ldots,q_m(x))$ and dividing the resulting
determinant by $\det U$. Expansion in that row gives
$c_m=1$. Each cofactor has modulus at most $m!(M_0+1)^m$;
division by $\det U\ge1/2$ yields the coefficient bound.

The exact confluent Newton interpolation identity is
\begin{align*}
 q_j(x)
 &=\sum_{r=0}^{m-1}[s_0,\ldots,s_r]q_j
                  \prod_{l<r}(x-s_l)\\
 &\quad+[s_0,\ldots,s_{m-1},x]q_j
                  \prod_{l<m}(x-s_l).
\end{align*}
The identity extends by continuity at every repeated knot,
including when $x$ is itself one of them. Subtracting the
indicated combination of the first $m$ rows from the last
row in the determinant defining $H$ gives the exact identity
\begin{equation}
 H(x)=p(x)^2\frac{\det V(x)}{\det U}.
 \label{eq:cu-factor}
\end{equation}
It is not obtained by dividing by the vanishing product.
The determinant ratio gives \eqref{eq:cu-ann} simultaneously
at all $x$, and $p$ annihilates $\sigma$ by construction.
\end{proof}

The essential difference from an additive small-time
approximation $H=p^2+O(T^2)$ is that the exact ratio
in \eqref{eq:cu-factor} is controlled \emph{before}
extracting the possibly arbitrarily small $p^2$. It follows
that for every cross-class pair
\begin{equation}
 \int H\,\dd(\rho-\sigma)=\int H\,\dd\rho
 \ge\tfrac13\int p^2\,\dd\rho\ge E(\rho)/3.
 \label{eq:cu-positive}
\end{equation}
A direct spacing certificate follows by drawing the disjoint
open intervals of radius $\Delta/3$ about the $K+1$ alternative
nodes. At least one contains no root of the $K$-root list,
so at that node all $K$ distances are at least $\Delta/3$.
Consequently every such $p$ obeys
$\int p^2\,\dd\rho\ge w_*(\Delta/3)^{2K}$,
regardless of padding or endpoint location. A sharper residual
bound is proved below.

\subsection{Conversion to measured absolute coordinates}
\label{subsec:cu-cost}

Use the specified fixed scaled grid, with $u_0=0$ and
$z_i=T^2u_i^2$. Write
$R_i=G_\rho(Tu_i)-G_\sigma(Tu_i)$ and $R=\max_i|R_i|$.
The mass difference is exactly zero. The distinct-time
barycentric formula gives, for $j\ge1$,
\begin{equation}
 \int q_j\,\dd(\rho-\sigma)
 =(-1)^j(2j+1)!\sum_{i=1}^j
 \frac{R_i}{2T u_i
              \prod_{\substack{0\le l\le j\\l\ne i}}(z_i-z_l)} .
 \label{eq:cu-barytime}
\end{equation}
In particular the missing $i=0$ term is a calibrated zero,
not a division by zero. Each denominator contains $j$
squared-time factors and a further physical factor $2Tu_i$.
Define the fixed positive constant
\begin{equation}
 L_0=\max_{1\le j\le m}\frac{(2j+1)!}{2}
          \sum_{i=1}^j
 \left(u_i\prod_{\substack{0\le l\le j\\l\ne i}}
                  |u_i^2-u_l^2|\right)^{-1}.
 \label{eq:cu-L}
\end{equation}
Then
$|\int q_j\,\dd(\rho-\sigma)|\le L_0T^{-2j-1}R
 \le L_0T^{-2m-1}R$ for $T\le1$.
The integral for $j=0$ vanishes. Proceeding from
\eqref{eq:cu-positive} and the coefficient estimate in
\eqref{eq:cu-ann}, we obtain
\begin{equation}
 R\ge c_1 T^{2m+1}E(\rho),\qquad
 c_1=(3H_* L_0)^{-1}.
 \label{eq:cu-lower}
\end{equation}
This proves the lower bound in \eqref{eq:cu-profile}.
The factor $T^{-1}$ beyond the divided differences in $t^2$
is indispensable for the physical absolute-error convention.
A cost stated only for normalized sinc integrals would
give a power $4K$, not $4K+1$. The witness may depend on a
hypothetical null; the disjointness certificate requires
no measurement of null parameters or additional moments.
The lower constant is for a fixed distinct scaled grid,
not for arbitrarily collapsing scaled grids.

\subsection{Ordinary positive Gaussian comparator with exact collision factor}
\label{subsec:cu-gauss}

For completeness, the degree-$(K-1)$ Gram form for any
legal alternative is positive definite, since no nonzero
polynomial of degree at most $K-1$ vanishes on $K+1$
distinct positive atoms. Thus there is a unique monic
degree-$K$ orthogonal polynomial $p_K$, which minimizes
\eqref{eq:cu-residual}: adding any lower-degree polynomial
changes its squared norm by the latter's squared norm.
It has $K$ distinct roots $Y_i$ strictly inside the support
hull. Indeed, if it has fewer than $K$ sign-changing
interior roots, multiply by the corresponding product of
linear factors. This multiplier has degree less than $K$;
the product with $p_K$ has constant sign on the closed
hull and is nonzero at some positive atom, contradicting
orthogonality. This proof also works for endpoint alternatives.
No uniform inverse Gram bound or root separation is needed.

Let $\ell_i$ denote the cardinal polynomials at $Y_i$ and
take $v_i=\int\ell_i\,\dd\rho$. Division of each polynomial of
degree at most $2K-1$ by $p_K$ has quotient of degree at most
$K-1$; its integrated product with $p_K$ is zero by
orthogonality, and the remainder is integrated exactly by
the cardinal formula. Hence $v_i=\int\ell_i^2\,\dd\rho>0$
and $\sum_i v_i=1$, and
$\sigma_{\mathrm G}=\sum_i v_i\delta_{Y_i}$ is a legal
ordinary Gaussian comparator matching every polynomial of
degree at most $2K-1$. This is the classical construction
of Lemma~\ref{lem:cs-gauss}; it is the ordinary rather than
the generalized exact-tag quadrature.

Let $P_t$ be the degree at most $m-1$ Hermite interpolant
of the actual physical response function $F_t(x)$, matching
its value and derivative at each $Y_i$. The confluent
Newton remainder is the exact identity
\begin{equation}
 F_t(x)-P_t(x)=p_K(x)^2
        [Y_1,Y_1,\ldots,Y_K,Y_K,x]F_t .
 \label{eq:cu-hermite}
\end{equation}
It holds at the interpolation nodes by continuity. By the
simplex formula the bracket is bounded in modulus by
$\sup_I|F_t^{(m)}|/m!$. Termwise differentiation in the
absolutely convergent entire series \eqref{eq:cu-response}
gives, for $0<t\le1$,
\begin{equation}
 \frac{\sup_{x\in I}|F_t^{(m)}(x)|}{m!}\le U_0t^{2m+1},
 \qquad U_0=2\sum_{l\ge0}
       \frac{\binom{m+l}{m}b^l}{(2m+2l+1)!}.
 \label{eq:cu-U}
\end{equation}
Quadrature exactness on $P_t$ and interpolation at $Y_i$
imply $G_\rho(t)-G_{\sigma_{\mathrm G}}(t)
=\int(F_t-P_t)\,\dd\rho$. Therefore
\begin{equation}
 |G_\rho(t)-G_{\sigma_{\mathrm G}}(t)|
 \le U_0t^{4K+1}E(\rho).
 \label{eq:cu-upper}
\end{equation}
More precisely the $n=m$ term of the order-$m$ bracket is
$2t^{2m+1}/(2m+1)!$, since $m$ is even; the terms $n>m$
are bounded by $(U_0-2/(2m+1)!)t^{2m+3}$. This proves
\begin{equation}
 G_\rho(t)-G_{\sigma_{\mathrm G}}(t)
 =t^{4K+1}E(\rho)
    \left[\frac{2}{(4K+1)!}+O(t^2)\right],
 \label{eq:cu-leading}
\end{equation}
where the remainder is uniform over all alternatives.
The coefficient is for this comparator, not an optimized
leading constant. The bound is relative to the collision
factor, since the full interpolatory remainder is multiplied
by the actual $p_K^2$ before integration. This supplies
the upper bound of \eqref{eq:cu-profile}, with $C_1=U_0$,
on the whole time window, independently of the chosen menu.

\subsection{Exact residual, cluster necessity and joint minimax rate}
\label{subsec:cu-cluster}

\begin{lemma}[Barycentric residual and diameter bound]
\label{lem:cu-cluster}
For $\rho\in\mathcal A_\Delta$ put
$P_i^*=\prod_{j\ne i}(x_i-x_j)$,
$D_\rho=x_K-x_0$, and
$S_K=\sum_{i=0}^K[i!(K-i)!]^{-2}$. Then
\begin{align}
 E(\rho)&=\left(\sum_{i=0}^K\frac1{w_i(P_i^*)^2}\right)^{-1},
 \label{eq:cu-Eexact}\\
 E(\rho)&\ge \frac{w_*\Delta^{2K}}{S_K},
 \qquad E(\rho)\ge
    \frac{w_*D_\rho^2\Delta^{2K-2}}{4(K+1)}.
 \label{eq:cu-Ebounds}
\end{align}
\end{lemma}
\begin{proof}
The values $p_i=p(x_i)$ uniquely specify a polynomial of
degree at most $K$. The leading coefficient in its cardinal
interpolation formula is $\sum_i p_i/P_i^*$, so the monic
condition is that this sum equal one. Weighted Cauchy--Schwarz
gives $\sum_iw_ip_i^2\ge (\sum_i1/(w_i(P_i^*)^2))^{-1}$,
with equality at $p_i=E/(w_iP_i^*)$, which indeed defines
a monic interpolant. This proves \eqref{eq:cu-Eexact}.
Ordering and spacing give
$|P_i^*|\ge\Delta^K i!(K-i)!$, yielding the first
bound in \eqref{eq:cu-Ebounds}. At each $x_i$, at least
one of the distances to another node is at least $D_\rho/2$,
while each other distance is at least $\Delta$.
The product is therefore at least
$(D_\rho/2)\Delta^{K-1}$ in modulus, giving the second bound.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:cu-main}]
For all alternatives, combine \eqref{eq:cu-lower} and
\eqref{eq:cu-Ebounds}. For the converse choose the equal-weight
equispaced cluster $x_i=a+i\Delta$, $w_i=1/(K+1)$.
It is legal even if the band or weight constraint is saturated,
and its minimum adjacent spacing is exactly $\Delta$.
Here \eqref{eq:cu-Eexact} gives exactly
\begin{equation}
 E(\rho)=\frac{\Delta^{2K}}{(K+1)S_K}.
 \label{eq:cu-equal}
\end{equation}
For example $E/\Delta^{2K}=1/4,2/9,9/20$ for $K=1,2,3$,
respectively. Use its single ordinary Gaussian comparator
in \eqref{eq:cu-upper}, uniformly on the entire time window,
hence on every menu. The constants
\[
 c=\frac{c_1w_*}{S_K},\qquad C=\frac{U_0}{(K+1)S_K}
\]
with \eqref{eq:cu-T0} prove \eqref{eq:cu-rate};
\eqref{eq:cu-profile} was proved in
\eqref{eq:cu-lower} and \eqref{eq:cu-upper}.
Neither bound asks for any relation between $T$ and $\Delta$.
\end{proof}

\begin{corollary}[Full cluster is necessary at the worst order]
\label{cor:cu-necessity}
If a sequence of alternatives admits nulls with
$\max_{t\in\mathcal M_T}|G_\rho(t)-G_\sigma(t)|
 \le A_0T^{4K+1}\Delta^{2K}$ for a fixed $A_0>0$, then
\begin{equation}
 D_\rho\le
 \sqrt{\frac{4(K+1)A_0}{w_* c_1}}\,\Delta.
 \label{eq:cu-diameter}
\end{equation}
Conversely, a full cluster with $D_\rho=O(\Delta)$ admits
a legal comparator attaining the same order on the whole
time window.
\end{corollary}
\begin{proof}
Apply \eqref{eq:cu-lower} and the second inequality of
\eqref{eq:cu-Ebounds} and cancel the positive common
factors. Conversely test $p=(x-x_0)^K$ in
\eqref{eq:cu-residual}, giving $E(\rho)\le D_\rho^{2K}$,
and apply \eqref{eq:cu-upper}.
\end{proof}
In particular, for $K>1$ a partial collision with fixed
positive total diameter has a worst-order-normalized
separation on the fixed grid growing at least as
$\Delta^{-2}$. We do not assert a sharp coefficient
for partial clusters or a unique optimal node pattern.

The two-sided law holds for every point of the feasible
rectangle, not merely when $T^2\ll\Delta^{2K}$.
It covers $\Delta=\exp(-1/T^2)$, for example.
If $\Delta=0$ is interpreted as allowing distinct alternatives
with no uniform spacing lower bound, the infimum is zero
at every fixed $T>0$, by arbitrarily small equal-weight
clusters. For $T>T_0$ this last assertion follows from
the same Hermite product estimate with a finite
$T$-dependent derivative bound. This is an infimum of
distances, not an assertion of exact aliases between
distinct finite spectra at a separating menu.

In the deterministic error contract, the fixed grid
suffices when
$\delta_{\mathrm{obs}}<cT^{4K+1}\Delta^{2K}/2$.
Conversely, if
$\delta_{\mathrm{obs}}\ge CT^{4K+1}\Delta^{2K}/2$,
the constructed pair has a common admissible midpoint
record for every fixed menu, even pointwise over the
entire window. Constants are unoptimized, and no equality
at an optimized threshold is asserted.

\subsection{Relation to the exact-count theorem and prior resolution limits}

The preceding exact-count theorem, Theorem~\ref{thm:cs-main},
remains intact. Its exact sufficiency at $2K$ distinct
positive times uses the ECT evaluation determinant on a
signed difference with at most $2K+1$ distinct support
points; the relevant prefix of normalized rows cannot
annihilate a nonzero signed vector. The confluence estimates
above preserve that argument irrespective of how close
the distinct physical time or spatial nodes are.
For smaller menus the preceding section establishes exact
positive generalized Gaussian aliases; in its classical
principal-representation argument the alternative moment
point is interior because a nonzero nonnegative supporting
generalized polynomial would have at least
$2(K+1)-e\ge2K$ zeros counting multiplicity, where $e\le2$
is the number of endpoint atoms, contradicting the
$2K-1$ ECT zero bound. The lower principal representation
has $K$ interior nodes. This is distinct from the ordinary
Gaussian approximate comparator used here.
The fixed-spacing local existence proof in
Lemma~\ref{lem:cs-ggauss} is not a uniform conditioning
estimate as spacing shrinks, and the present quantitative
theorem makes no new fewer-tag or adaptive causal claim.

Classical ECT moment-space theory and generalized quadrature
are credited in Refs.~\cite{CSKarlinStudden,CSMaRokhlinWandzura,CSDetteSchorning}.
Ordinary Gaussian quadrature and its Jacobi construction
are also classical~\cite{CUGolubWelsch}. The closest
comparison for the spatial collision exponent is the
positive Fourier number-detection problem of
Liu, He and Ammari~\cite{CSLiuHeAmmari},
whose number-resolution bounds scale as
$\Omega^{-1}(\sigma/m_{\min})^{1/(2n-2)}$ for $n$
positive sources (here $n=K+1$ in the analogous count).
Conditioning and recovery of clustered Fourier sources
are studied in Refs.~\cite{CUBatenkovCondition,CUBatenkovRecovery}.
These results are in a different measurement geometry;
the actual row variable here is $t^2$, the spatial
variable is squared frequency, the mass is exactly
calibrated, the readings are real physical sine responses,
and the extra factor $2t$ changes the absolute precision.
A formal bandwidth substitution does not establish
\eqref{eq:cu-rate}. The specific contribution is the
collision-uniform combination of the normalized positive
annihilator and Hermite product remainder for these actual
finite causal tags, not a new general superresolution or
quadrature theorem or an exhaustive novelty claim.

The Euclidean low-frequency-fraction theorem concerns
a different spectral class, calibration and time window.
No shrinking thermal gap result follows from the
present squared-frequency spacing limit. The conclusions
are for fixed $K$, fixed strictly positive band and
positive weight floor, exactly known oscillator-weighted
mass and predetermined menus. They are not uniform in
growing $K$, a vanishing weight floor, or loss of
calibration; they do not establish pointwise spectral
reconstruction, quantum sampling complexity, an adaptive
causal theorem, superiority of either physical interface,
or a mass-gap statement about an interacting quantum
field theory.

\section{Discussion and limitations}

The thermal theorem concerns support-versus-low-fraction discrimination on a fixed compact normalized positive spectral class. It does not recover a spectrum pointwise or detect an arbitrary infinitesimal low fraction at finite budget. Positivity and the finite moment dual are established mathematical tools~\cite{Lawrence,Abbott}, and the Schur and Chebyshev identities used here are classical. The sharper content of the present argument is the relative, time-menu-uniform exterior coefficient comparison for the actual normalized cosh rows, the fixed-null construction required by an adaptive policy, and the matching physical grid with exact mass-preserving factorial-tail converse. In this problem directly measuring powers of frequency would be a different information model; neither the proof of the noisy pair nor the statistic requires such an oracle. The former uses moments only internally to construct adversaries, the latter uses exact identities of actual tags. We have not established that no related specific rate has appeared elsewhere.

The conclusions require $\Omega,B,S,g,\Delta$ fixed, with a nontrivial high interval, a nontrivial low interval, continuous access to allowed times and independent exact calibration of total mass. A fixed time grid, additional sum rules, derivative bounds on spectra, loss of exact normalization, unbounded ultraviolet support, or jointly shrinking gap are different problems. In the degenerate case $S=0$, additional copies of the one permitted tag cannot defeat deterministic bounded errors. If $g+\Delta=\Omega$, the atomic null is a Dirac at $\Omega$, so one midpoint reading can distinguish every positive low fraction at zero noise; a smooth null is then absent. If the strict low set is empty there is no positive-weight alternative; a closed singleton at zero may admit a static atom but cannot have positive smooth-density mass. No singular version of \eqref{eq:geom} is used in these cases.

Deterministic adaptation is exhausted here at the stated asymptotic scales, not at the level of exact finite-budget equality. The exact proof fixes a null before a policy but permits the other spectrum to depend on that policy; it does not provide a pair or a prior sufficient to control arbitrary randomized paths. We make no randomized-adaptive assertion. The noisy logarithmic equivalent does not establish a multiplicative prefactor, statistical shot-complexity, or stochastic averaging gain.

The causal results are of a different type: fixed $K$, a strictly positive compact frequency band and fixed positive minimum alternative weight, and predetermined shrinking-window menus with exact oscillator-weighted mass. The fixed-spacing theorem is retained in full; the collision-uniform theorem now allows the squared-frequency spacing to shrink independently of the horizon. The $2K$ exact-tag threshold and the fixed-spacing $T^{4K+1}$ absolute precision law rely on classical Gaussian quadrature and moment-rank ideas, with a uniform verification for the actual sine rows. At variable squared-frequency spacing $\Delta$, Theorem~\ref{thm:cu-main} gives $\Theta(T^{4K+1}\Delta^{2K})$ through a confluent positive physical-row annihilator and a collision-retaining Hermite remainder. The worst-order alternatives require full clustering on the $\Delta$ scale on the fixed scaled grid. This is an order statement, not an optimized prefactor or a uniform bound for collapsing scaled tag grids. Their meaning is atom-count discrimination, not low-frequency-fraction certification for arbitrary spectral measures. Neither theorem implies superiority of an interface, stable analytic continuation, an adaptive causal threshold, or general quantum-field-theory reconstruction.

Finally frequency here is a transition frequency in a normalized thermal two-point spectral representation. A low-frequency transition is not in general a low particle mass, and positivity of an admissible probability is not existence of a theory obeying all axioms, other correlators, sum rules and ultraviolet constraints of an interacting quantum field theory. The theorem is a spectral-functional resolution limit, not a statement about the existence or absence of an interacting-field mass gap.

\section*{Reproducibility}
All analytical statements above follow from the displayed proofs. The accompanying source includes two independent high-precision numerical diagnostic scripts for the fixed-menu and adaptive constructions, including a direct confluent solve, normalized kernel identities, clustered rows, and averaged columns. They test positivity, mass, determinant ratios and physical readout discrepancies at finite samples. Numerical quadrature and finite precision are not a proof of exact replay for discontinuous policies or uniform-in-time error bounds; those claims are established analytically.

The two accompanying causal checkers replay the exact rational predecessor, classical positive quadratures, small-time exponent, and generalized quadrature with clustered and near-zero tags; the independent checker uses direct divided differences, hypergeometric derivatives, Jacobi compression and 350-digit arithmetic. All exact and asymptotic claims are analytical.

Two further unchanged collision-uniform checkers use high precision:
\begin{itemize}
\item \texttt{check\_t159\_b\_r01.py}: 280-digit arithmetic;
\item \texttt{check\_t159\_b\_r02.py}: 570-digit arithmetic.
\end{itemize} They compare physical sine responses, positive Gaussian residuals, endpoint and padded nulls, confluent normalized determinants and severe collisions (including squared-frequency spacing $10^{-75}$). The independent checker uses actual sinc differences, repeated-knot derivatives and discrete Jacobi compression rather than the first checker's homogeneous-polynomial series and Gram solve. These finite diagnostics are not interval-certified proofs.

\section*{AI usage declaration}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author’s direction. The author personally checked and understood some, but not all, parts of the work.

\end{document}